\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage{tikz}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Plane graphs that are fragile for mirrors at every p below 1/2},pdfauthor={Yan Ru Pei},pdfkeywords={Lorentz mirror model, fragility, pivotal vertices, medial graph, Wheatstone bridge, substitution, hierarchical gadgets, uniform spanning tree, percolation at criticality}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pat}{\pi}
\newcommand{\mH}{\mathsf H}
\newcommand{\mV}{\mathsf V}
\newcommand{\mX}{\mathsf X}
\newcommand{\bl}{\mathrm{bl}}
\newcommand{\wh}{\mathrm{wh}}
\newcommand{\cro}{\mathrm{cr}}
\newcommand{\Br}{\mathrm{Br}}
\newcommand{\hs}{h_*}
\newcommand{\bT}{\mathbf T}
\title{Plane graphs that are fragile for mirrors at every \(p\) below \(1/2\)}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
In the mirror model on a plane \(4\)-regular graph, Zerner calls the graph \(p\)-fragile for mirrors if infinite trajectories occur with positive probability and, almost surely, the two halves of every infinite trajectory meet at infinitely many vertices, each of which is pivotal. For his chains and trees of braids, fragility holds at a single value of \(p\), and he asked whether some graph is \(p\)-fragile for mirrors at two different values of \(p\). We construct a plane \(4\)-regular multigraph that is \(p\)-fragile for mirrors for every \(p\in(0,\frac12)\), and not for \(p=\frac12\). It is a chain of parallel stacks of hierarchical gadgets: the \(n\)-th gadget arises from a single vertex by substituting the medial graph of the Wheatstone bridge into itself \(n\) times. On the diagonal \(r=p\), one substitution step maps the probability \(h\) that a gadget lets light pass straight to \(f(h)=h+8h^2-44h^3+75h^4-38h^5\). The map \(f\) is increasing on \([0,\frac12]\), and every \(h\in(0,\frac12)\) is attracted to its fixed point \(h_*=(14-2\sqrt{11})/19\). So the pass probabilities of the gadgets converge to \(h_*\) at every \(p\in(0,\frac12)\), and one choice of stack sizes makes the chain critical at all these \(p\) at once. At \(p=\frac12\) the pass probability stays \(\frac12\); infinite trajectories exist, but the trajectory through the first edge, when infinite, has only finitely many pivots. Placing such stacks along the edges of a random one-ended subtree of \(\Z^2\), with Zerner's height-based indices and gadget depths of order \(\log\log\) of the index, gives a factor of the tree that is almost surely \(p\)-fragile for mirrors for every \(p\in(0,\frac12)\) at once. For the uniform spanning tree its law is invariant under all symmetries of \(\Z^2\) and mixing, and it has finite intensity given the polynomial tail of the tree's height, which is sketched in the literature and on which Zerner's stationary example also rests. The first version of this paper answered Zerner's question with chains of stacked two-vertex series gadgets, \(p\)-fragile for mirrors exactly at \(p\in\{\frac3{10},\frac12\}\), and with graphs that are \(p\)-fragile for mirrors at any prescribed pair \(0<p_1<p_2\le\frac12\) and at most one further value of \(p\). These results are kept, and the first now also has a stationary version. For chains of tangles, the set of \(p\) at which the chain is \(p\)-fragile for mirrors is always the intersection of an \(F_\sigma\) set and a \(G_\delta\) set. An ancillary script checks the exact formulas by exhaustive enumeration.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the Lorentz mirror model on \(\mathbb Z^2\), each vertex independently carries a two-sided mirror along one of the two diagonals, each with probability \(p\in(0,\frac12]\), and no mirror with probability \(1-2p\). Light travels along the edges, is reflected by the mirrors and passes straight through empty vertices. For \(p=\frac12\) all trajectories are almost surely finite, and it is conjectured that the same holds for every \(p\in(0,\frac12)\); see \cite{grimmett-pog} and \cite[Section~1]{zerner}. Quas \cite[Theorem~3]{quas} showed, as recalled in \cite[Section~1]{zerner}, that for \(0<p<\frac12\), almost surely, the two halves of any infinite trajectory, cut at an edge, meet at infinitely many vertices. Zerner \cite{zerner} observed that each such vertex is pivotal, called graphs on which infinite trajectories exist and all of them have this property \emph{\(p\)-fragile for mirrors}, and constructed such graphs.

\paragraph{Setting.} We use Zerner's setting \cite[Section~4, p.~7]{zerner}. Let \(M\) be a connected \(4\)-regular multigraph embedded in \(\R^2\) such that every compact set meets only finitely many edges. Its faces can be colored black and white so that every edge separates a black face from a white one. At each vertex there are three ways to pair the four half-edges: in state \(\bl\) they are paired around the two white corners, in state \(\wh\) around the two black corners, and in state \(\cro\) (a crossing) opposite half-edges are paired. For \(p,r>0\) with \(p+r\le 1\), let \(\PP_{p,r}\) be the product measure under which the vertices are independently in the states \(\bl,\wh,\cro\) with probabilities \(p,r,1-p-r\). For \(r=p\) the coloring plays no role, and on \(\mathbb Z^2\) the measure \(\PP_{p,p}\) is the Lorentz mirror model. Following the pairings partitions the edges into \emph{trajectories}, which are finite closed trails or bi-infinite trails. For an edge \(e\) let \(C_e\) be its trajectory, \(I_e=\{|C_e|=\infty\}\), and let \(\Pi_e\) be the set of vertices at which a change to another state of positive probability changes whether \(I_e\) occurs \cite[p.~8]{zerner}. On \(I_e\), removing \(e\) splits \(C_e\) into two one-sided infinite \emph{halves}.

\begin{definition}[Zerner {\cite[Proposition~12 and Definition~13, p.~8]{zerner}}]\label{def:fragile}
\(M\) is \emph{\((p,r)\)-fragile for mirrors} if \(\PP_{p,r}[I_e]>0\) for some edge \(e\), and \(\PP_{p,r}[|\Pi_e|=\infty\mid I_e]=1\) for every edge \(e\). It is \emph{\(p\)-fragile for mirrors} if it is \((p,p)\)-fragile for mirrors.
\end{definition}

Zerner's Proposition~12 shows that if \(\PP_{p,r}[I_e]>0\) for one edge then this holds for every edge, and that the second condition holds for every edge as soon as it holds for one; it is also equivalent to \(\Pi_e\neq\emptyset\) almost surely on \(I_e\) for every \(e\). By his Lemma~11, on \(I_e\) the set \(\Pi_e\) consists of the vertices visited by both halves of \(C_e\). So Definition~\ref{def:fragile} says that infinite trajectories exist and that, almost surely, the two halves of every infinite trajectory meet infinitely often.

Zerner's examples are medial graphs of bundled one-ended trees, in which every edge of a tree is replaced by a bundle of parallel edges; the medial graph of a bundle is a \emph{braid}. For a chain or tree of braids he proved that \((p,r)\)-fragility for mirrors is equivalent to \(p\)-fragility of the bundled tree for bond percolation \cite[Propositions~14 and~15]{zerner}, which by \cite[Proposition~3]{zerner} forces \(p\) to be the critical point of the tree. So each of his graphs is \(p\)-fragile for mirrors at most at one value of \(p\). He remarked that the proof of \(p=p_c\) rests on the monotonicity of Bernoulli percolation in \(p\), which mirrors lack, and asked \cite[Question, p.~10]{zerner} whether some connected \(4\)-regular multigraph embedded in \(\R^2\), with every compact set meeting only finitely many edges, is ``\(p\)-fragile for mirrors for two different values of \(p\)''. We answer this question affirmatively, in a strong form: one graph can be \(p\)-fragile for mirrors for all \(p\in(0,\frac12)\) at once, and so can a stationary random graph, which has finite intensity given a tail bound for the uniform spanning tree that is sketched in the literature (Theorem~\ref{thm:stationary} and the discussion after it).

\paragraph{Main results.} The graphs are built from the \emph{wheel} \(W\) of Figure~\ref{fig:wheel}(a). Its vertices are \(a,b,c,d\) at the corners \((-1,1)\), \((1,1)\), \((1,-1)\), \((-1,-1)\) of a square and \(z\) at the centre. Its edges are the four sides of the square and the four segments from \(z\) to the corners. Its exits \(\mathrm{NW},\mathrm{NE},\mathrm{SE},\mathrm{SW}\) leave \(a,b,c,d\) along the outward diagonals. The wheel is the medial graph of the Wheatstone bridge, with the edges through the outer corners at the two terminals cut into the four exits. For tangles \(R\) and \(G\), the tangle \(R[G]\) is obtained by replacing every vertex of \(R\) by a copy of \(G\) (Section~\ref{sec:tangles}). Let \(G_0\) be a single vertex and \(G_{n+1}=W[G_n]\), so that \(G_n\) has \(5^n\) vertices, and let
\[
\hs=\frac{14-2\sqrt{11}}{19}\approx0.3877,\qquad b=1-\hs=\frac{5+2\sqrt{11}}{19}\approx0.6123 .
\]

\begin{theorem}\label{thm:interval}
For \(n\ge3\) let \(k_n=\lceil\log_{1/b}(n\log^2 n)\rceil\), where \(\log\) without a base is the natural logarithm. Let \(T_n=G_n^{\parallel k_n}\) be the parallel stack of \(k_n\) copies of \(G_n\), and let \(M\) be the chain \(T_3,T_4,T_5,\dots\), closed off at its left end by an edge \(e\) (Figure~\ref{fig:wheel}(c)). Then \(M\) is a connected \(4\)-regular multigraph embedded in \(\R^2\) such that every compact set meets only finitely many edges, and for \(p\in(0,\frac12]\),
\[
M \text{ is \(p\)-fragile for mirrors} \iff p\in(0,\tfrac12).
\]
For \(p=\frac12\) there is almost surely an infinite trajectory, while \(|\Pi_e|<\infty\) almost surely on \(I_e\).
\end{theorem}

The mechanism is a substitution map with an attracting fixed point. On the diagonal \(r=p\), the wheel lets light pass straight (pattern \(\mH\)) with probability \(f(p)\) and, by its rotation symmetry, turns it back (pattern \(\mV\)) with the same probability, where
\[
f(h)=h+8h^2-44h^3+75h^4-38h^5,\qquad f(h)-h=h^2(1-2h)(19h^2-28h+8).
\]
If a gadget passes light straight and turns it back with the same probability \(h\), then substituting it into every vertex of the wheel gives a gadget with both probabilities equal to \(f(h)\) (Corollary~\ref{cor:law}). Hence \(G_n\) passes light straight with probability \(f^n(p)\). The map \(f\) is increasing on \([0,\frac12]\) and fixes \(0\), \(\hs\) and \(\frac12\), with \(f(h)>h\) on \((0,\hs)\) and \(f(h)<h\) on \((\hs,\frac12)\). So \(f^n(p)\to\hs\) for every \(p\in(0,\frac12)\): the pass probability of \(G_n\) forgets \(p\). A stack of \(k\) copies of \(G_n\) turns light back with probability at most \((1-f^n(p))^k\), which is close to \(b^k\), and the stack sizes are tuned to the single level \(b\) as in \cite[Example~6]{zerner}. This makes the chain critical at every \(p\in(0,\frac12)\) at once. The infinitely many meetings come from copies of \(G_{n-1}\) in which the two strands cross. By planarity, crossing strands share a vertex (Lemma~\ref{lem:cross}), and the substitution passes such meetings on to \(G_n\) (Lemma~\ref{lem:subst}). At \(p=\frac12\) there are no crossings. Then \(f(\frac12)=\frac12\), a stack of \(k\) copies of \(G_n\) turns light back with probability \(2^{-k}\), which is much smaller than \(b^k\), so light crosses the stacks easily: infinite trajectories exist, with finitely many pivots. Finitely many gadget types cannot do this: for chains of stacks of finitely many fixed tangles, the fragility set lies in finitely many level sets of non-constant polynomials (Remark~\ref{rem:finite}). Here the gadgets change along the chain, and \(f\) makes the tuning work for every \(p\) at once.

The second result is a stationary version. Zerner \cite[Theorem~1]{zerner} places bundles along the edges of a random one-ended subtree \(\bT\) of \(\Z^2\), with sizes chosen from the heights \(H(x)\) of the trees of descendants. We place stacks of wheel gadgets instead. Here \(A(x)\) is the ancestor of a vertex \(x\) of \(\bT\), that is, its neighbour on the ray from \(x\) to infinity, and \(H(x)=\max\{n\ge0:A^n(y)=x\text{ for some }y\in V(\bT)\}\) \cite[(4), p.~5]{zerner}.

\begin{theorem}\label{thm:stationary}
For \(i\ge0\) let \(k_i'=\lceil\log_{1/b}((i+3)\log^2(i+3))\rceil\), \(L(i)=\lceil2\log\log(i+16)\rceil\) and \(T_i'=G_{L(i)}^{\parallel k_i'}\). Let \(\bT\) be a random one-ended subtree of \(\Z^2\). There is a function \(\iota:\N_0\times\N\to\N_0\) with \(\iota(a,a')\le a\), depending only on the law of \(\bT\) and on a fixed enumeration of \(\Z^2\), with the following property. Let \(M\) be the plane graph obtained by placing a copy of \(T'_{\iota(H(x),H(A(x)))}\) along every edge \(\{x,A(x)\}\) of \(\bT\) and joining the exits around every vertex of \(\bT\) as in Section~\ref{sec:trees}. Then \(M\) is a factor of \(\bT\), and it is a connected \(4\)-regular multigraph embedded in \(\R^2\) such that every compact set meets only finitely many edges. Almost surely, \(M\) is \(p\)-fragile for mirrors for every \(p\in(0,\frac12)\), and it is not \(\frac12\)-fragile for mirrors: for \(p=\frac12\), infinite trajectories exist almost surely, while for the corner arc \(e\) at any leaf of \(\bT\) (Section~\ref{sec:trees}), \(|\Pi_e|<\infty\) almost surely on \(I_e\). If \(\bT\) is stationary and \(\E[(\log(H(0)+2))^5;\,0\in V(\bT)]<\infty\), then the expected number of vertices of \(M\) in any unit square is finite.
\end{theorem}

Here a \emph{factor} of \(\bT\) is a random object \(\Phi(\bT)\), where \(\Phi\) is a measurable map that commutes with all symmetries \(\sigma\) of \(\Z^2\), and its law is invariant under every symmetry of \(\Z^2\) that preserves the law of \(\bT\), and mixing under translations if the law of \(\bT\) is \cite[p.~2]{zerner}. The uniform spanning tree of \(\Z^2\) is one-ended, its law is invariant under all symmetries of \(\Z^2\) and mixing, and \(\PP[H(0)\ge n]=n^{-3/5+o(1)}\); see \cite[p.~7]{zerner} and the references there. The tail bound is recorded in \cite[Table~1]{lls} for the intrinsic diameter of the past of the origin, which is at least \(H(0)\); there the two-dimensional case is only sketched \cite[Remarks~1.4 and~3.6]{lls}, and Zerner's stationary example relies on the same input \cite[p.~7]{zerner}. Any bound \(\PP[H(0)\ge n]\le Cn^{-\delta}\) with \(\delta>0\) gives the moment condition of Theorem~\ref{thm:stationary}. Granted this tail bound, Theorem~\ref{thm:stationary} gives, for the uniform spanning tree, a random plane graph of finite intensity, whose law is invariant under all symmetries of \(\Z^2\) and mixing, and which is almost surely \(p\)-fragile for mirrors for every \(p\in(0,\frac12)\).

\paragraph{Finite fragility sets.} The first version of this paper \cite{pei-v1} answered Zerner's question with the following two results, which we keep.

\begin{theorem}\label{thm:main}
For \(n\ge3\) let \(k_n=\lceil\log_{4/3}(n\log^2 n)\rceil\). Let \(U\) be the tangle formed by two vertices in series, let \(B_k\) be \(k\) copies of \(U\) stacked in parallel, and let \(M\) be the chain \(B_{k_3},B_{k_4},B_{k_5},\dots\), closed off at its left end by an edge \(e\) (Figure~\ref{fig:gadget}). Then \(M\) is a connected \(4\)-regular multigraph embedded in \(\R^2\) such that every compact set meets only finitely many edges, and for \(p\in(0,\frac12]\),
\[
M \text{ is \(p\)-fragile for mirrors} \iff p\in\{\tfrac{3}{10},\tfrac12\}.
\]
Moreover, for \(p\in(\frac3{10},\frac12)\) all trajectories are almost surely finite, and for \(p\in(0,\frac3{10})\) infinite trajectories exist almost surely while, on \(I_e\), \(|\Pi_e|<\infty\) almost surely.
\end{theorem}

\(M\) is the medial graph of the plane multigraph with vertices \(0,1,2,\dots\) and \(k_{n+3}\) internally disjoint paths of length two between \(n\) and \(n+1\), that is, of Zerner's chain of bundles with every edge subdivided once. The mechanism is in the gadget \(U\). A braid of \(k\) vertices passes light straight (pattern \(\mH\)) if and only if it contains a black mirror, which has probability \(1-(1-p)^k\), increasing in \(p\). Two vertices in series pass light straight if both are mirrors of the passing kind or if both are crossings, which has probability
\[
h_U(p)=p^2+(1-2p)^2 .
\]
This function decreases on \((0,\frac25]\) and increases on \([\frac25,\frac12]\), and \(h_U(p)-\frac14=5(p-\frac3{10})(p-\frac12)\). A parallel stack of \(k\) copies of \(U\) turns light back with probability of order \((1-h_U)^k\), and the multiplicities \(k_n\) make the chain critical exactly on the level set \(\{h_U=\frac14\}\). Corollary~\ref{cor:ladder-tree} gives a stationary version, fragile exactly at \(\frac3{10}\) and \(\frac12\). The next result shows that any two values can be realized.

\begin{theorem}\label{thm:pair}
Let \(0<p_1<p_2\le\frac12\). There is a connected \(4\)-regular multigraph embedded in \(\R^2\) such that every compact set meets only finitely many edges, which is \(p\)-fragile for mirrors at \(p=p_1\) and at \(p=p_2\), and at most at one further value of \(p\in(0,\frac12]\). If \(p_2<\frac12\), it can be chosen \(p\)-fragile for mirrors exactly at \(p\in\{p_1,p_2\}\).
\end{theorem}

The graph alternates Zerner's braids, tuned to \(p_1\), with parallel stacks of \(m\) vertices in series, tuned to \(p_2\); Theorem~\ref{thm:pair-precise} gives the precise construction and fragility set. For \(p_2=\frac12\) our construction is fragile at a third value \(p_3\in(p_1,\frac12)\); Theorem~\ref{thm:main} realizes the pair \(\{\frac3{10},\frac12\}\) exactly. Proposition~\ref{prop:borel} shows that for every chain of tangles the set of \(p\) at which it is \(p\)-fragile for mirrors is the intersection of an \(F_\sigma\) set and a \(G_\delta\) set. Which sets occur is open (Remark~\ref{rem:sets}).

\paragraph{Credit and organization.} The question, the notion of fragility and the tools we rely on are Zerner's \cite{zerner}: Lemma~11 and Proposition~12; the Borel--Cantelli argument from the proof of his Proposition~14, which we transfer from braids to general tangles; the tuning of Example~6; the reduction of trees to chains in the proof of his Proposition~15; and the height-based index scheme of Theorem~9 with the factor construction of Corollary~10 and Theorem~1. The medial graph of the Wheatstone bridge and the substitution of a tangle into the vertices of another, as in the construction of hierarchical lattices, are standard. We use them on the diagonal \(r=p\), where the crossing state gives the substitution map an attracting fixed point. Section~\ref{sec:tangles} sets up tangles, their compositions and substitution. Section~\ref{sec:stacks} computes the laws of parallel stacks and series tangles. Section~\ref{sec:subst} proves the substitution lemma and analyses the wheel map \(f\). Section~\ref{sec:chains} adapts Zerner's argument to chains of tangles, and Section~\ref{sec:proofs} proves Theorems~\ref{thm:interval}, \ref{thm:main} and~\ref{thm:pair}. Section~\ref{sec:trees} treats trees of tangles and proves Theorem~\ref{thm:stationary}. Section~\ref{sec:remarks} contains remarks and open questions, and Section~\ref{sec:wheelcomp} computes the wheel polynomial.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.78,every node/.style={font=\small},v/.style={circle,fill,inner sep=1.3pt},g/.style={circle,fill=gray,inner sep=1pt}]
\begin{scope}
\draw[gray,dashed] (-2,0) -- (0,2) -- (2,0) -- (0,-2) -- cycle; \draw[gray,dashed] (0,2) -- (0,-2);
\node[g,label={[gray]left:\(s\)}] at (-2,0) {}; \node[g,label={[gray]right:\(t\)}] at (2,0) {};
\node[g] at (0,2) {}; \node[g] at (0,-2) {};
\node[v,label={above:\(a\)}] (a) at (-1,1) {}; \node[v,label={above:\(b\)}] (b) at (1,1) {};
\node[v,label={below:\(c\)}] (c) at (1,-1) {}; \node[v,label={below:\(d\)}] (d) at (-1,-1) {};
\node[v,label={right:\(z\)}] (z) at (0,0) {};
\draw[thick] (a) -- (b) -- (c) -- (d) -- (a); \draw[thick] (a) -- (c); \draw[thick] (b) -- (d);
\draw[thick] (a) -- ++(135:0.75) node[above left=-2pt] {NW}; \draw[thick] (b) -- ++(45:0.75) node[above right=-2pt] {NE};
\draw[thick] (c) -- ++(-45:0.75) node[below right=-2pt] {SE}; \draw[thick] (d) -- ++(-135:0.75) node[below left=-2pt] {SW};
\node at (0,-3.05) {(a) \(W\)};
\end{scope}
\begin{scope}[xshift=5.4cm]
\foreach \p/\q in {-1/1,1/1,1/-1,-1/-1} { \coordinate (w\p\q) at (\p,\q); }
\draw[thick] (-1,1) -- (1,1) -- (1,-1) -- (-1,-1) -- cycle; \draw[thick] (-1,1) -- (1,-1); \draw[thick] (1,1) -- (-1,-1);
\draw[thick] (-1,1) -- ++(135:0.9); \draw[thick] (1,1) -- ++(45:0.9); \draw[thick] (1,-1) -- ++(-45:0.9); \draw[thick] (-1,-1) -- ++(-135:0.9);
\foreach \p/\q in {-1/1,1/1,1/-1,-1/-1,0/0} { \filldraw[fill=white,thick] (\p,\q) circle (0.33); \node at (\p,\q) {\(G\)}; }
\node at (0,-3.05) {(b) \(W[G]\)};
\end{scope}
\begin{scope}[xshift=8.6cm]
\foreach \x/\lab in {0/T_3,1.9/T_4,3.8/T_5} {
  \draw (\x,-0.7) rectangle (\x+1.1,0.7); \node at (\x+0.55,0) {\(\lab\)};
}
\foreach \x in {1.1,3.0} { \draw[thick] (\x,0.5) -- (\x+0.8,0.5); \draw[thick] (\x,-0.5) -- (\x+0.8,-0.5); }
\draw[thick] (4.9,0.5) -- (5.4,0.5); \draw[thick] (4.9,-0.5) -- (5.4,-0.5); \node at (5.75,0) {\(\cdots\)};
\draw[thick] (0,0.5) to[out=180,in=180,looseness=1.6] node[left] {\(e\)} (0,-0.5);
\node at (2.7,-3.05) {(c) the chain of Theorem~\ref{thm:interval}};
\end{scope}
\end{tikzpicture}
\caption{(a) The wheel \(W\) (black) is the medial graph of the Wheatstone bridge (gray, dashed) with terminals \(s\) and \(t\); the edges through the outer corners at \(s\) and \(t\) are cut into the four exits. (b) The substitution \(W[G]\): every vertex of \(W\) is replaced by a copy of a tangle \(G\), whose exits \(\mathrm{NW},\mathrm{NE},\mathrm{SE},\mathrm{SW}\) are attached to the half-edges of that vertex in clockwise order. (c) The chain of Theorem~\ref{thm:interval}, with \(T_n=G_n^{\parallel k_n}\); the east exits of each tangle are joined to the west exits of the next, and the edge \(e\) joins the two west exits of the first.}
\label{fig:wheel}
\end{figure}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.05,every node/.style={font=\small},v/.style={circle,fill,inner sep=1.4pt}]
\begin{scope}
\node[v] (a) at (0,0) {}; \node[v] (b) at (1.2,0) {};
\draw[thick] (a) to[out=45,in=135] (b); \draw[thick] (a) to[out=-45,in=-135] (b);
\draw[thick] (a) -- ++(135:0.6) node[above left=-2pt] {NW}; \draw[thick] (a) -- ++(-135:0.6) node[below left=-2pt] {SW};
\draw[thick] (b) -- ++(45:0.6) node[above right=-2pt] {NE}; \draw[thick] (b) -- ++(-45:0.6) node[below right=-2pt] {SE};
\node at (0.6,-2.25) {(a) \(U\)};
\end{scope}
\begin{scope}[xshift=3.6cm,yshift=1.3cm]
\foreach \i/\y in {1/0,2/-1.3,3/-2.6} {
  \node[v] (a\i) at (0,\y) {}; \node[v] (b\i) at (1.2,\y) {};
  \draw[thick] (a\i) to[out=45,in=135] (b\i); \draw[thick] (a\i) to[out=-45,in=-135] (b\i);
}
\foreach \i/\j in {1/2,2/3} {
  \draw[thick] (a\i) to[out=-135,in=135] (a\j); \draw[thick] (b\i) to[out=-45,in=45] (b\j);
}
\draw[thick] (a1) -- ++(135:0.5); \draw[thick] (b1) -- ++(45:0.5);
\draw[thick] (a3) -- ++(-135:0.5); \draw[thick] (b3) -- ++(-45:0.5);
\node at (0.6,-3.55) {(b) \(B_3\)};
\end{scope}
\begin{scope}[xshift=7.2cm]
\foreach \x/\lab in {0/B_{k_3},1.9/B_{k_4},3.8/B_{k_5}} {
  \draw (\x,-0.7) rectangle (\x+1.1,0.7); \node at (\x+0.55,0) {\(\lab\)};
}
\foreach \x in {1.1,3.0} { \draw[thick] (\x,0.5) -- (\x+0.8,0.5); \draw[thick] (\x,-0.5) -- (\x+0.8,-0.5); }
\draw[thick] (4.9,0.5) -- (5.4,0.5); \draw[thick] (4.9,-0.5) -- (5.4,-0.5); \node at (5.75,0) {\(\cdots\)};
\draw[thick] (0,0.5) to[out=180,in=180,looseness=1.6] node[left] {\(e\)} (0,-0.5);
\node at (2.7,-2.25) {(c) the chain of Theorem~\ref{thm:main}};
\end{scope}
\end{tikzpicture}
\caption{(a) The gadget \(U\): two vertices in series, joined by two edges. (b) The ladder \(B_3\): three copies of \(U\) stacked in parallel; it is the medial graph of three parallel paths of length two, with the edges through the two outer corners cut into the four exits. (c) The chain of Theorem~\ref{thm:main}.}
\label{fig:gadget}
\end{figure}

\section{Zerner's tools and tangles}\label{sec:tangles}

\paragraph{Results we use.} We use two results of Zerner as stated, for every \(p,r>0\) with \(p+r\le 1\).

\begin{lemma}[{\cite[Lemma~11, p.~8]{zerner}}]\label{lem:z11}
On \(I_e\), a vertex belongs to \(\Pi_e\) if and only if both halves of \(C_e\) visit it.
\end{lemma}

\begin{proposition}[{\cite[Proposition~12, p.~8]{zerner}}]\label{prop:z12}
If \(\PP_{p,r}[I_e]>0\) for some edge \(e\), then this holds for every edge, almost surely there is an infinite trajectory, and the following are equivalent: (A) \(\PP_{p,r}[|\Pi_e|=\infty\mid I_e]=1\) for every edge \(e\); (E) \(\PP_{p,r}[|\Pi_e|=\infty\mid I_e]=1\) for some edge \(e\); (A\('\)) \(\PP_{p,r}[|\Pi_e|\ge1\mid I_e]=1\) for every edge \(e\).
\end{proposition}

With Definition~\ref{def:fragile} this gives three criteria for a fixed edge \(e\): (F1) if \(\PP_{p,r}[I_e]>0\) and \(\PP_{p,r}[|\Pi_e|=\infty\mid I_e]=1\), then \(M\) is \((p,r)\)-fragile for mirrors, by (E); (F2) if \(\PP_{p,r}[I_e]>0\) and \(\PP_{p,r}[|\Pi_e|=\infty\mid I_e]<1\), it is not, since (A) fails; (F3) if \(\PP_{p,r}[I_e]=0\), it is not, since by Proposition~\ref{prop:z12} no edge \(f\) has \(\PP_{p,r}[I_f]>0\).

\paragraph{Tangles.} A \emph{tangle} \(T\) is a finite connected multigraph drawn without crossings in the interior of a closed disc \(D\), together with four \emph{exits}: arcs from vertices of \(T\) to four points of \(\partial D\), named \(\mathrm{NW},\mathrm{NE},\mathrm{SE},\mathrm{SW}\) in clockwise order, which meet each other and the edges only at their initial vertices and meet \(\partial D\) only at their endpoints. Every vertex has exactly four half-edges, counting exits. We call \(\mathrm{NW},\mathrm{SW}\) the west exits, \(\mathrm{NE},\mathrm{SE}\) the east exits, \(\mathrm{NW},\mathrm{NE}\) the top exits and \(\mathrm{SW},\mathrm{SE}\) the bottom exits. Every vertex \(u\) we draw has its half-edges labelled \(\mathrm{NW}_u,\mathrm{NE}_u,\mathrm{SE}_u,\mathrm{SW}_u\) in clockwise order, and we write its three pairings as
\begin{gather*}
\mH_u=\{\mathrm{NW}_u\text{--}\mathrm{NE}_u,\ \mathrm{SW}_u\text{--}\mathrm{SE}_u\},\qquad
\mV_u=\{\mathrm{NW}_u\text{--}\mathrm{SW}_u,\ \mathrm{NE}_u\text{--}\mathrm{SE}_u\},\\
\mX_u=\{\mathrm{NW}_u\text{--}\mathrm{SE}_u,\ \mathrm{NE}_u\text{--}\mathrm{SW}_u\}.
\end{gather*}
\(\mH_u\) and \(\mV_u\) pair adjacent half-edges, so they are the states \(\bl\) and \(\wh\) in some order, and \(\mX_u=\cro\). Under \(\PP_{p,p}\) each vertex is independently \(\mH,\mV,\mX\) with probabilities \(p,p,1-2p\). If the black corners at \(u\) face west and east, as at the vertices of a braid \cite[Figure~3]{zerner}, then \(\mH_u=\bl\) and \(\mV_u=\wh\), and under \(\PP_{p,r}\) the probabilities are \(p,r,s\) with \(s=1-p-r\). We say that such a vertex is in \emph{braid orientation}.

Fix states at all vertices of \(T\). Consider the graph whose nodes are the half-edges of \(T\) (two for each edge, one for each exit), with a link between the two half-edges of every edge and between the two half-edges paired at every vertex. Every node has degree two, except the four exits, which have degree one. Hence this \emph{half-edge graph} is a disjoint union of cycles and of exactly two paths with endpoints at the exits. These two paths are the \emph{strands} of \(T\); a strand \emph{visits} a vertex if it contains one of its half-edges. The \emph{pattern} \(\pat\) of \(T\) is the pairing of the exits by the strands: \(\mH=\{\mathrm{NW}\text{--}\mathrm{NE},\mathrm{SW}\text{--}\mathrm{SE}\}\) (light passes straight), \(\mV=\{\mathrm{NW}\text{--}\mathrm{SW},\mathrm{NE}\text{--}\mathrm{SE}\}\) (light turns back) or \(\mX=\{\mathrm{NW}\text{--}\mathrm{SE},\mathrm{NE}\text{--}\mathrm{SW}\}\) (light crosses). The \emph{west strands} are the strands through \(\mathrm{NW}\) and \(\mathrm{SW}\); they are two different strands unless \(\pat=\mV\). In pattern \(\mH\) we call the strands \(\mathrm{NW}\text{--}\mathrm{NE}\) and \(\mathrm{SW}\text{--}\mathrm{SE}\) the top and the bottom strand. When \(T\) is part of a \(4\)-regular graph, the trajectories run through \(T\) along its strands and cycles. Under a product measure we write
\[
h_T=\PP(\pat=\mH),\quad v_T=\PP(\pat=\mV),\quad x_T=\PP(\pat=\mX),
\]
\(\mu^{\mH}_T\) for the probability that \(\pat=\mH\) and the two strands share a vertex, \(\mu^{\mX}_T\) for the same with \(\mX\), and \(m_T=\mu^{\mH}_T+\mu^{\mX}_T\), the probability that \(\pat\ne\mV\) and the two west strands share a vertex. For \(q\in[0,\frac12]\) let \(\PP_q\) be the product measure on the states of \(T\) under which every vertex is independently \(\mH,\mV,\mX\) with probabilities \(q,q,1-2q\), so that \(\PP_q=\PP_{q,q}\) for \(q>0\). We write \(h_T(q),v_T(q),x_T(q),\mu^{\mH}_T(q),m_T(q)\) for the quantities above under \(\PP_q\); they are polynomials in \(q\). Since \(\mH_u\) and \(\mV_u\) are the two pairings of adjacent half-edges, \(\PP_q\) does not depend on how the labels at a vertex are chosen, as long as they are in cyclic order.

\begin{lemma}[Crossing strands meet]\label{lem:cross}
Fix states at all vertices of a tangle \(T\). If \(\pat=\mX\), then the two strands of \(T\) share a vertex. In particular \(\mu^{\mX}_T=x_T\) under every product measure.
\end{lemma}

\begin{proof}
Let \(\gamma\) and \(\gamma'\) be the strands from \(\mathrm{NW}\) to \(\mathrm{SE}\) and from \(\mathrm{NE}\) to \(\mathrm{SW}\), viewed as curves in \(D\) that run along the edges and exits they use. Map \(D\) by an orientation-preserving homeomorphism onto the square \([-1,1]^2\) so that the endpoints of the exits \(\mathrm{NW},\mathrm{NE},\mathrm{SE},\mathrm{SW}\) go to the midpoints of the left, top, right and bottom sides, in this clockwise order. Then \(\gamma\) joins the left side to the right side and \(\gamma'\) joins the top side to the bottom side inside the square, so they have a common point \cite{maehara}. This point is not on \(\partial D\), which \(\gamma\) and \(\gamma'\) meet only at their four distinct endpoints. It is not an interior point of an edge or of an exit either, because edges and exits are drawn without crossings and each edge lies in exactly one component of the half-edge graph. Hence it is a vertex visited by both strands.
\end{proof}

\paragraph{Compositions.} For tangles \(T_1,T_2\), the \emph{parallel} composition \(T_1\perp T_2\) places \(T_1\) above \(T_2\), joins the exit \(\mathrm{SW}\) of \(T_1\) to the exit \(\mathrm{NW}\) of \(T_2\) by an arc on the west and \(\mathrm{SE}\) of \(T_1\) to \(\mathrm{NE}\) of \(T_2\) by an arc on the east; its exits are \(\mathrm{NW},\mathrm{NE}\) of \(T_1\) and \(\mathrm{SW},\mathrm{SE}\) of \(T_2\). The \emph{series} composition \(T_1\rhd T_2\) places \(T_1\) west of \(T_2\) and joins \(\mathrm{NE}\) of \(T_1\) to \(\mathrm{NW}\) of \(T_2\) and \(\mathrm{SE}\) of \(T_1\) to \(\mathrm{SW}\) of \(T_2\); its exits are the west exits of \(T_1\) and the east exits of \(T_2\). Both are tangles. We write \(T^{\parallel k}=T_1\perp\dots\perp T_k\) for \(k\) copies of \(T\) stacked from top (\(T_1\)) to bottom (\(T_k\)), and \(S_m\) for \(m\) single vertices \(u_1,\dots,u_m\) in series from west to east, all in braid orientation. Then \(\Br_k\), the parallel stack of \(k\) single vertices, is Zerner's braid with \(k\) vertices \cite[pp.~8--9]{zerner}; \(U=S_2\) is the gadget, and \(B_k=U^{\parallel k}\) is the ladder. In general \(S_m^{\parallel k}\) is the medial graph of \(k\) internally disjoint paths of length \(m\) between two vertices, with the edges through the outer corners at these two vertices cut into the four exits; this is why its vertices are in braid orientation.

\paragraph{Substitution.} Let \(R\) be a tangle in a disc \(D\), and for every vertex \(u\) of \(R\) let \(G_u\) be a tangle. Choose pairwise disjoint closed discs \(D_u\) in the interior of \(D\), where \(D_u\) contains \(u\) in its interior and meets the drawing of \(R\) only in initial segments of the four half-edges at \(u\). Replace the part of the drawing inside \(D_u\) by a copy of \(G_u\), carried over by an orientation-preserving homeomorphism from the disc of \(G_u\) onto \(D_u\) that maps the endpoints of the exits \(\mathrm{NW},\mathrm{NE},\mathrm{SE},\mathrm{SW}\) of \(G_u\) to the points where the half-edges \(\mathrm{NW}_u,\mathrm{NE}_u,\mathrm{SE}_u,\mathrm{SW}_u\) cross \(\partial D_u\). The result \(R[(G_u)_u]\) is a tangle with the exits of \(R\). An edge of \(R\) from the half-edge \(\alpha\) at \(u\) to the half-edge \(\beta\) at \(w\) becomes an edge from the exit \(\alpha\) of \(G_u\) to the exit \(\beta\) of \(G_w\), and an exit of \(R\) at the half-edge \(\alpha\) of \(u\) now starts at the exit \(\alpha\) of \(G_u\). It is connected because \(R\) and the \(G_u\) are, and every vertex has the four half-edges it has in its copy. We write \(R[G]\) if every \(G_u\) is a copy of \(G\). For instance, \(T_1\perp T_2\) and \(T_1\rhd T_2\) arise from \(\Br_2\) and from \(S_2\) by substituting \(T_1\) and \(T_2\) at their two vertices.

\section{Stacks and series}\label{sec:stacks}

\begin{lemma}[Stacks]\label{lem:stack}
Let \(T\) be a tangle, \(k\ge1\), and \(T^{\parallel k}=T_1\perp\dots\perp T_k\). Fix states, let \(\pat_i\) be the pattern of \(T_i\) and \(\pat\) that of \(T^{\parallel k}\).
\begin{enumerate}
\item[(a)] If no \(\pat_i\) equals \(\mH\), then \(\pat=\mV\) if the number of \(i\) with \(\pat_i=\mX\) is even and \(\pat=\mX\) if it is odd. Each strand of \(T^{\parallel k}\) consists of one strand of every \(T_i\), and the two strands of \(T^{\parallel k}\) share a vertex if and only if the two strands of some \(T_i\) do.
\item[(b)] If some \(\pat_i\) equals \(\mH\), let \(i_1\) and \(i_2\) be the smallest and the largest such \(i\). Then \(\pat=\mH\). The strand through \(\mathrm{NW}\) visits only vertices of \(T_1,\dots,T_{i_1}\) and runs through \(T_{i_1}\) along its top strand; the strand through \(\mathrm{SW}\) visits only vertices of \(T_{i_2},\dots,T_k\) and runs through \(T_{i_2}\) along its bottom strand. Hence the two west strands share no vertex if \(i_1<i_2\), and if \(i_1=i_2=i\) they share a vertex if and only if the two strands of \(T_i\) do.
\item[(c)] If the copies are independent with \((h,v,x)=(h_T,v_T,x_T)\), then
\begin{gather}
h_{T^{\parallel k}}=1-(1-h)^k,\qquad v_{T^{\parallel k}}=\frac{(1-h)^k+(v-x)^k}{2},\qquad x_{T^{\parallel k}}=\frac{(1-h)^k-(v-x)^k}{2},\label{eq:stacklaw}\\
k\,\mu^{\mH}_T(1-h)^{k-1}\le m_{T^{\parallel k}}\le k\,\mu^{\mH}_T(1-h)^{k-1}+x_{T^{\parallel k}},\label{eq:stackmeet}
\end{gather}
with equality on the right if \(\mu^{\mX}_T=x_T\).
\end{enumerate}
\end{lemma}

\begin{proof}
The arcs joining consecutive copies connect each bottom exit of \(T_i\) to the top exit of \(T_{i+1}\) on the same side.

(a) In the patterns \(\mV\) and \(\mX\), each strand of \(T_i\) joins a top exit to a bottom exit. The trail from \(\mathrm{NW}\) of \(T_1\) therefore runs through one strand of \(T_1\) to a bottom exit, crosses to a top exit of \(T_2\), and so on; by induction it passes \(T_1,\dots,T_k\) in order, using one strand of each, and ends at a bottom exit of \(T_k\). Pattern \(\mV\) keeps the side (west or east) and \(\mX\) switches it, while the joining arcs keep it; so the trail ends at \(\mathrm{SW}\) of \(T_k\) if and only if the number of \(\mX\)-copies is even. The trail from \(\mathrm{NE}\) of \(T_1\) enters \(T_1\) at the other top exit, so it uses the other strand of \(T_1\), leaves at the other bottom exit, enters \(T_2\) at the other top exit, and by induction uses the other strand of every copy. These two trails contain the four exits, so they are the strands of \(T^{\parallel k}\). Since different copies have disjoint vertex sets, the strands share a vertex if and only if they do so inside some copy.

(b) The trail from \(\mathrm{NW}\) descends as in (a) through \(T_1,\dots,T_{i_1-1}\) and enters \(T_{i_1}\) at a top exit. Since \(\pat_{i_1}=\mH\), it runs along the top strand of \(T_{i_1}\) and leaves through the other top exit, which is joined to the bottom exit of \(T_{i_1-1}\) not used on the way down. It then ascends through the other strands of \(T_{i_1-1},\dots,T_1\) and ends at \(\mathrm{NE}\) of \(T_1\). By the same argument turned upside down, the trail from \(\mathrm{SW}\) of \(T_k\) ascends to \(T_{i_2}\), runs along its bottom strand and descends to \(\mathrm{SE}\) of \(T_k\). So \(\pat=\mH\), the first trail visits only \(T_1,\dots,T_{i_1}\) and the second only \(T_{i_2},\dots,T_k\). If \(i_1=i_2=i\), the only copy visited by both is \(T_i\), where they run along its two strands.

(c) The pattern is \(\mH\) if and only if some copy is \(\mH\). It is \(\mV\) if and only if no copy is \(\mH\) and an even number \(j\) of copies are \(\mX\), which has probability \(\sum_{j\text{ even}}\binom kj x^jv^{k-j}=\frac12[(v+x)^k+(v-x)^k]\), and \(v+x=1-h\); similarly for \(\mX\) with \(j\) odd. By (a) and (b), \(\pat\ne\mV\) and the west strands of \(T^{\parallel k}\) share a vertex if and only if either exactly one copy is \(\mH\) and its two strands share a vertex, which has probability \(k\mu^{\mH}_T(1-h)^{k-1}\), or no copy is \(\mH\), an odd number of copies are \(\mX\), and some copy has two strands that share a vertex. The last event is contained in \(\{\pat=\mX\}\), and it coincides with it up to a null set if every \(\mX\)-copy almost surely has strands that share a vertex, because an odd number is at least one.
\end{proof}

By Lemma~\ref{lem:cross}, \(\mu^{\mX}_T=x_T\) for every tangle, so equality always holds on the right of \eqref{eq:stackmeet}. For a single vertex in braid orientation, \((h,v,x)=(p,r,s)\) and \(\mu^{\mH}=p\), \(\mu^{\mX}=s\), since a single vertex in pattern \(\mH\) or \(\mX\) is visited by both strands. With \(q=1-p\), Lemma~\ref{lem:stack}(c) gives for the braid
\begin{equation}\label{eq:braid}
v_{\Br_k}=\frac{q^k+(r-s)^k}{2}=b_k,\qquad x_{\Br_k}=\frac{q^k-(r-s)^k}{2}=d_k,\qquad m_{\Br_k}=kpq^{k-1}+d_k ,
\end{equation}
which is Zerner's formula \cite[(9), p.~9]{zerner}, together with the meeting law implicit in the case analysis of his proof of Proposition~14: exactly one black mirror gives one meeting, two or more give none, and in the absence of black mirrors both connections visit every vertex.

\begin{lemma}[Series]\label{lem:series}
Fix states in \(S_m\). If some vertex is \(\mV\), then \(\pat=\mV\). Otherwise \(\pat=\mH\) if the number of \(\mX\)-vertices is even, \(\pat=\mX\) if it is odd, and each west strand visits all of \(u_1,\dots,u_m\). Consequently, under \(\PP_{p,r}\),
\[
h_{S_m}=\frac{(p+s)^m+(p-s)^m}{2},\quad v_{S_m}=1-(1-r)^m,\quad x_{S_m}=\frac{(p+s)^m-(p-s)^m}{2},
\]
and \(\mu^{\mH}_{S_m}=h_{S_m}\), \(\mu^{\mX}_{S_m}=x_{S_m}\).
\end{lemma}

\begin{proof}
This is Lemma~\ref{lem:stack}(a),(b) turned by a quarter turn, which exchanges series with parallel and \(\mH\) with \(\mV\); we give the direct argument. If no vertex is \(\mV\), every vertex pairs each of its west half-edges with an east half-edge, on the same row for \(\mH\) and on the other row for \(\mX\). So the trail from \(\mathrm{NW}\) passes \(u_1,\dots,u_m\) eastwards and ends at an east exit, on the top row if and only if the number of \(\mX\)'s is even, and the trail from \(\mathrm{SW}\) also passes every vertex, through its other pair. If \(u_j\) is the first \(\mV\)-vertex, the trail from \(\mathrm{NW}\) passes \(u_1,\dots,u_{j-1}\) eastwards, is turned back at \(u_j\), and returns westwards through the other pairs of \(u_{j-1},\dots,u_1\) to \(\mathrm{SW}\). The formulas follow by counting the number of \(\mX\)-vertices.
\end{proof}

At \(r=p\) we have \(p+s=1-p\) and \(p-s=3p-1\), so that
\begin{equation}\label{eq:hS}
h_{S_m}(p)=\frac{(1-p)^m+(3p-1)^m}{2}\qquad(r=p).
\end{equation}
For \(m=2\) we obtain the gadget law, which we record together with the facts used later.

\begin{lemma}[The gadget \(U\)]\label{lem:gadget}
Let \(r=p\in(0,\frac12]\). The gadget \(U=S_2\) passes light straight, turns it back and crosses it with probabilities
\[
h_U=p^2+(1-2p)^2=1-4p+5p^2,\qquad v_U=2p-p^2,\qquad x_U=2p(1-2p),
\]
and \(v_U-x_U=3p^2\). If \(U\) does not turn light back, both west strands visit both vertices, so \(\mu^{\mH}_U=h_U\) and \(\mu^{\mX}_U=x_U\). The function \(h_U\) is strictly decreasing on \((0,\frac25]\) and strictly increasing on \([\frac25,\frac12]\), with minimum \(h_U(\frac25)=\frac15\), and
\[
h_U(p)-\tfrac14=5\big(p-\tfrac3{10}\big)\big(p-\tfrac12\big).
\]
In particular \(h_U=\frac14\) exactly at \(p\in\{\frac3{10},\frac12\}\), \(h_U>\frac14\) on \((0,\frac3{10})\) and \(h_U<\frac14\) on \((\frac3{10},\frac12)\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:series}: \(U\) passes straight if both vertices are \(\mH\) (probability \(p^2\)) or both are \(\mX\) (probability \((1-2p)^2\)), it turns back if some vertex is \(\mV\), and it crosses if one vertex is \(\mH\) and the other \(\mX\). Further \(h_U'=10p-4\), and \(5(p-\frac3{10})(p-\frac12)=5p^2-4p+\frac34\).
\end{proof}

We write \(a(p)=1-h_U(p)=p(4-5p)\). On \((0,\frac12]\) we have \(0<a\le\frac45\) and \(a-3p^2=4p(1-2p)\ge0\). These formulas are polynomial identities, so they also hold under \(\PP_q\) for \(q\in[0,\frac12]\) with \(p\) replaced by \(q\).

\section{Substitution and the wheel}\label{sec:subst}

\begin{lemma}[Substitution]\label{lem:subst}
Let \(R\) be a tangle, \(G_u\) a tangle for each vertex \(u\) of \(R\), and fix states at all vertices of \(R[(G_u)_u]\). For each vertex \(u\) of \(R\) let \(\sigma(u)\in\{\mH_u,\mV_u,\mX_u\}\) be the pairing of the half-edges of \(u\) that corresponds to the pattern of \(G_u\): \(\sigma(u)=\mH_u\) if \(G_u\) has pattern \(\mH\), and so on.
\begin{enumerate}
\item[(a)] Put every vertex \(u\) of \(R\) in the state \(\sigma(u)\). The strands of \(R[(G_u)_u]\) arise from the strands of \(R\) by replacing every passage through a vertex \(u\), along a pair \(\{\alpha,\beta\}\) of \(\sigma(u)\), by the strand of \(G_u\) that joins its exits \(\alpha\) and \(\beta\). In particular, \(R[(G_u)_u]\) has the same pattern as \(R\), and its strand from an exit visits a vertex \(y\) of \(G_u\) if and only if the strand of \(R\) from the same exit passes through \(u\) along a pair whose strand in \(G_u\) visits \(y\).
\item[(b)] The two strands of \(R[(G_u)_u]\) share a vertex if and only if some vertex \(u\) of \(R\) is visited by both strands of \(R\) in the states \(\sigma\) and the two strands of \(G_u\) share a vertex. This happens in particular if some vertex \(u\) visited by both strands of \(R\) has \(\sigma(u)=\mX_u\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let \(\Gamma\) be the half-edge graph of \(R[(G_u)_u]\) (Section~\ref{sec:tangles}). For each \(u\), the nodes of \(\Gamma\) at vertices of \(G_u\), with the links of the edges of \(G_u\) and of the pairings at its vertices, form the half-edge graph \(\Gamma_u\) of \(G_u\). Its nodes of degree one are the four exits of \(G_u\), and it is the union of the two strands of \(G_u\) and of cycles. The remaining links of \(\Gamma\) come from the edges of \(R\): an edge of \(R\) between the half-edge \(\alpha\) at \(u\) and the half-edge \(\beta\) at \(w\) gives a link between the exit \(\alpha\) of \(G_u\) and the exit \(\beta\) of \(G_w\). The exits of \(R[(G_u)_u]\) are the exits of copies that sit at exits of \(R\). Now replace in \(\Gamma\) every strand of every \(G_u\) by a single link between its two end nodes, and delete the cycles of the \(\Gamma_u\). If we identify the exit \(\alpha\) of \(G_u\) with the half-edge \(\alpha\) of \(u\), we obtain exactly the half-edge graph of \(R\) in the states \(\sigma\). Indeed, the links of the edges of \(R\) are unchanged, and the new link at \(u\) joins \(\alpha\) and \(\beta\) if and only if the strand of \(G_u\) joins the exits \(\alpha\) and \(\beta\), that is, if and only if \(\{\alpha,\beta\}\) is a pair of \(\sigma(u)\). The cycles of the \(\Gamma_u\) are components of \(\Gamma\), since they contain no exit of a copy and hence no link of an edge of \(R\). Every other component of \(\Gamma\) is mapped by the contraction onto a component of the half-edge graph of \(R\), paths onto paths with the same end nodes and cycles onto cycles, and the contraction can be undone by reinserting the strands of the copies. This proves the first sentence of (a), and the rest of (a) follows, because a strand of \(R[(G_u)_u]\) visits a vertex of \(G_u\) only inside the strands of \(G_u\) inserted into it.

(b) Let \(\gamma_1,\gamma_2\) be the strands of \(R\) in the states \(\sigma\), and \(\tilde\gamma_1,\tilde\gamma_2\) those of \(R[(G_u)_u]\). Each pair of \(\sigma(u)\) lies in exactly one component of the half-edge graph of \(R\). So if \(\gamma_1\) and \(\gamma_2\) both visit \(u\), each passes through \(u\) along one pair, and they use different pairs; by (a), \(\tilde\gamma_1\) and \(\tilde\gamma_2\) then contain the two different strands of \(G_u\), one each. Let \(y\) be a vertex of \(G_u\) visited by \(\tilde\gamma_1\) and by \(\tilde\gamma_2\). By (a), both \(\gamma_1\) and \(\gamma_2\) pass through \(u\), and \(y\) lies on the strands of \(G_u\) inserted into \(\tilde\gamma_1\) and into \(\tilde\gamma_2\), which are the two different strands of \(G_u\). So these share \(y\). Conversely, if \(u\) is visited by \(\gamma_1\) and \(\gamma_2\) and the two strands of \(G_u\) share a vertex \(y\), then \(\tilde\gamma_1\) and \(\tilde\gamma_2\) contain one strand of \(G_u\) each and both visit \(y\). The last assertion follows from Lemma~\ref{lem:cross}.
\end{proof}

\begin{corollary}[Law of a substitution]\label{cor:law}
Let \(q\in[0,\frac12]\), and let \(R\) and \(G\) be tangles with \(h_G(q)=v_G(q)=:h\). Under \(\PP_q\) on the states of \(R[G]\), the pairings \(\sigma(u)\), \(u\in V(R)\), of Lemma~\ref{lem:subst} are independent, and each is \(\mH_u,\mV_u,\mX_u\) with probabilities \(h,h,1-2h\). Consequently,
\[
h_{R[G]}(q)=h_R(h),\qquad v_{R[G]}(q)=v_R(h),\qquad x_{R[G]}(q)=x_R(h),
\]
and \(\mu^{\mH}_{R[G]}(q)\ge\varphi_R(h)\), where \(\varphi_R(h)\) is the \(\PP_h\)-probability that \(R\) has pattern \(\mH\) and some vertex of \(R\) that is visited by both strands of \(R\) is in state \(\mX\).
\end{corollary}

\begin{proof}
The pairing \(\sigma(u)\) is a function of the states in the copy \(G_u\), the copies have disjoint vertex sets, and each copy has the law of \(G\). Since \(2h+x_G(q)=1\), we have \(h\in[0,\frac12]\), and \((\sigma(u))_u\) has the law \(\PP_h\) on the states of \(R\). The identities follow from Lemma~\ref{lem:subst}(a), and the inequality from Lemma~\ref{lem:subst}(b).
\end{proof}

\paragraph{The wheel.} At every vertex of \(W\) we label the half-edges by their directions. At \(a\), \(\mathrm{NW}_a\) is the exit, \(\mathrm{NE}_a\) the side to \(b\), \(\mathrm{SE}_a\) the spoke to \(z\) and \(\mathrm{SW}_a\) the side to \(d\). At \(b\), \(\mathrm{NW}_b,\mathrm{NE}_b,\mathrm{SE}_b,\mathrm{SW}_b\) are the side to \(a\), the exit, the side to \(c\) and the spoke. At \(c\) they are the spoke, the side to \(b\), the exit and the side to \(d\). At \(d\) they are the side to \(a\), the spoke, the side to \(c\) and the exit. At \(z\) they are the spokes to \(a,b,c,d\). This fixes the tangles \(G_n=W[G_{n-1}]\). The rotation of the plane by \(90^\circ\) about \(z\) maps \(W\) onto itself, permutes \(a\to b\to c\to d\to a\) and the exits \(\mathrm{NW}\to\mathrm{NE}\to\mathrm{SE}\to\mathrm{SW}\to\mathrm{NW}\), and maps pairings of adjacent half-edges to pairings of adjacent half-edges. So it preserves \(\PP_q\) and exchanges the patterns \(\mH\) and \(\mV\). Hence \(h_W=v_W\).

\begin{lemma}[The wheel]\label{lem:wheel}
For \(q\in[0,\frac12]\),
\[
h_W(q)=v_W(q)=f(q):=q+8q^2-44q^3+75q^4-38q^5,\qquad x_W(q)=1-2f(q).
\]
Moreover, with \(\PP_q\)-probability at least \(\psi(q):=q^2(1-q)(1-2q)^2\), the wheel has pattern \(\mH\) and its centre \(z\) is in state \(\mX\) and is visited by both strands. In particular \(\varphi_W(q)\ge\psi(q)\).
\end{lemma}

The proof, a finite case analysis, is in Section~\ref{sec:wheelcomp}. Enumerating the \(3^5\) states shows \(\varphi_W=14\psi\) exactly; we use only the lower bound.

\begin{corollary}[The gadgets]\label{cor:gadgets}
For \(n\ge0\) and \(q\in[0,\frac12]\), \(h_{G_n}(q)=v_{G_n}(q)=f^n(q)\) and \(x_{G_n}(q)=1-2f^n(q)\), where \(f^n\) is the \(n\)-th iterate of \(f\). For \(n\ge1\), \(\mu^{\mH}_{G_n}(q)\ge\psi(f^{n-1}(q))\).
\end{corollary}

\begin{proof}
For the single vertex \(G_0\), \((h,v,x)=(q,q,1-2q)\). If the claim holds for \(G_{n-1}\), Corollary~\ref{cor:law} with \(R=W\) and \(G=G_{n-1}\), together with Lemma~\ref{lem:wheel}, gives it for \(G_n=W[G_{n-1}]\).
\end{proof}

\begin{lemma}[The wheel map]\label{lem:dyn}
Let \(\hs=(14-2\sqrt{11})/19\).
\begin{enumerate}
\item[(a)] \(f(h)-h=h^2(1-2h)(19h^2-28h+8)\). The fixed points of \(f\) in \([0,\frac12]\) are \(0\), \(\hs\) and \(\frac12\); \(f(h)>h\) on \((0,\hs)\) and \(f(h)<h\) on \((\hs,\frac12)\).
\item[(b)] \(f'\ge\frac{11}{27}\) on \([0,\frac12]\). So \(f\) is strictly increasing and maps \([0,\frac12]\) onto itself and \((0,\frac12)\) onto itself.
\item[(c)] For every \(q\in(0,\frac12)\), the iterates \(f^n(q)\) lie in \((0,\frac12)\), are monotone in \(n\), and converge to \(\hs\).
\item[(d)] \(f'(\hs)=1-4\sqrt{11}\,\hs^2(1-2\hs)\approx0.5522\), and \(0<f'(\hs)<\frac35\). For every \(\lambda\in(f'(\hs),1)\) and \(q\in(0,\frac12)\) there is \(C=C(q,\lambda)<\infty\) such that \(|f^n(q)-\hs|\le C\lambda^n\) for all \(n\ge0\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The identity follows by expanding. The quadratic \(19h^2-28h+8\) has the roots \((14\pm2\sqrt{11})/19\). The larger one exceeds \(1\), since \(2\sqrt{11}>5\). The smaller one is \(\hs\), and \(0<\hs<\frac12\) because \(4\cdot11<14^2\) and \(9^2<16\cdot11\). So the quadratic is positive on \([0,\hs)\) and negative on \((\hs,\frac12]\), while \(h^2(1-2h)>0\) on \((0,\frac12)\).

(b) Expanding shows that, with \(u=h-\frac13\),
\[
f'(h)=1+16h-132h^2+300h^3-190h^4=\frac{35}{81}-\frac{4}{27}\,u+u^2Q(u),\qquad Q(u)=\frac{124}{3}+\frac{140}{3}\,u-190u^2 .
\]
For \(h\in[0,\frac12]\) we have \(u\in[-\frac13,\frac16]\). The quadratic \(Q\) is concave, with \(Q(-\frac13)=\frac{14}3>0\) and \(Q(\frac16)=\frac{263}{6}>0\), so \(Q>0\) on \([-\frac13,\frac16]\). Hence \(f'(h)\ge\frac{35}{81}-\frac4{27}\cdot\frac16=\frac{11}{27}\). The rest follows from \(f(0)=0\) and \(f(\frac12)=\frac12\).

(c) If \(q\in(0,\hs)\), then \(q<f(q)<f(\hs)=\hs\) by (a) and (b). So \(f^n(q)\) increases and stays in \((0,\hs)\), and its limit is a fixed point of \(f\) in \((q,\hs]\), that is \(\hs\). If \(q\in(\hs,\frac12)\), the iterates decrease to \(\hs\) in the same way.

(d) Differentiating (a) at \(\hs\), where the quadratic vanishes, gives \(f'(\hs)=1+\hs^2(1-2\hs)(38\hs-28)\), and \(38\hs-28=-4\sqrt{11}\). This is less than \(1\) since \(\hs\in(0,\frac12)\), and positive by (b). Exact arithmetic in \(\mathbb Q(\sqrt{11})\) gives \(f'(\hs)=(18496\sqrt{11}-57557)/6859\), which is less than \(\frac35\) because \(18496\sqrt{11}<57557+\frac35\cdot6859\) (square both sides). Let \(\lambda\in(f'(\hs),1)\). By continuity there is \(\delta>0\) with \([\hs-\delta,\hs+\delta]\subset(0,\frac12)\) and \(f'\le\lambda\) there. By (c) there is \(n_0=n_0(q)\) with \(|f^n(q)-\hs|\le\delta\) for \(n\ge n_0\), and by the mean value theorem \(|f^{n+1}(q)-\hs|\le\lambda|f^n(q)-\hs|\) for these \(n\). Hence \(|f^n(q)-\hs|\le\lambda^{n-n_0}\) for \(n\ge n_0\), and also for \(n<n_0\), since then the left side is less than \(\frac12\) and the right side exceeds \(1\). Take \(C=\lambda^{-n_0}\).
\end{proof}

The constant \(n_0(q)\) in (d) tends to infinity as \(q\to0\) or \(q\to\frac12\). Near \(0\), \(f(h)=h+8h^2+O(h^3)\), and \(\frac12\) is repelling, since \(f'(\frac12)=\frac{13}8\). This non-uniformity is harmless: fragility is a property at a fixed \(p\), and it depends only on the tails of the series in Lemma~\ref{lem:chain}.

\section{Chains of tangles}\label{sec:chains}

The following lemma transfers the proof of \cite[Proposition~14]{zerner} from braids to arbitrary tangles.

\begin{lemma}[Chains]\label{lem:chain}
Let \((T_n)_{n\ge0}\) be tangles and let \(M\) be the chain \(T_0\rhd T_1\rhd T_2\rhd\cdots\), in which \(\mathrm{NE}\) of \(T_n\) is joined to \(\mathrm{NW}\) of \(T_{n+1}\) and \(\mathrm{SE}\) of \(T_n\) to \(\mathrm{SW}\) of \(T_{n+1}\), with an additional edge \(e\) joining the two west exits of \(T_0\). Fix \(p,r\), write \(\PP=\PP_{p,r}\), let \(\pat_n\) be the pattern of \(T_n\), \(v_n=v_{T_n}\) and \(m_n=m_{T_n}\).
\begin{enumerate}
\item[(i)] \(M\) is a connected \(4\)-regular multigraph embedded in \(\R^2\) such that every compact set meets only finitely many edges.
\item[(ii)] \(I_e=\bigcap_n\{\pat_n\ne\mV\}\), so \(\PP[I_e]=\prod_n(1-v_n)\), which is positive if and only if \(v_n<1\) for all \(n\) and \(\sum_nv_n<\infty\).
\item[(iii)] On \(I_e\), \(\Pi_e=\bigcup_n(S_n\cap S_n')\), where \(S_n,S_n'\) are the vertex sets of the two west strands of \(T_n\). Hence on \(I_e\), \(|\Pi_e|=\infty\) if and only if infinitely many of the independent events \(\{\pat_n\ne\mV,\ S_n\cap S_n'\neq\emptyset\}\) occur; these have probabilities \(m_n\).
\item[(iv)] \(M\) is \((p,r)\)-fragile for mirrors if and only if \(v_n<1\) for all \(n\), \(\sum_nv_n<\infty\) and \(\sum_nm_n=\infty\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Draw \(T_n\) in a disc of radius \(\frac13\) about \((n,0)\), the joining arcs in the strips \(n\le x\le n+1\), and \(e\) to the west of the first disc. All half-edges are used, every compact set meets only finitely many discs and arcs, and \(M\) is connected because every \(T_n\) is.

(ii) Let \(\gamma,\gamma'\) be the two trails of \(C_e\) that start along \(e\) into \(\mathrm{NW}\) and \(\mathrm{SW}\) of \(T_0\). We claim that if \(\pat_0,\dots,\pat_{N-1}\ne\mV\), then for \(n<N\) the trails \(\gamma\) and \(\gamma'\) run through \(T_n\) along its two west strands, one each, and they enter \(T_N\) through its two west exits, one each. For \(N=0\) this holds by the definition of \(e\). If it holds for \(N\) and \(\pat_N\ne\mV\), then the two west strands of \(T_N\) are different and end at the two east exits of \(T_N\), which are joined to the two west exits of \(T_{N+1}\). If \(N\) is the first index with \(\pat_N=\mV\), the trails enter \(T_N\) through its two west exits, which are joined by a strand of \(T_N\), so \(C_e\) is a closed trail. If no \(\pat_n\) is \(\mV\), then \(C_e\) contains all the arcs joining consecutive tangles and is infinite. The patterns depend on disjoint sets of vertices and are therefore independent, which gives the product formula; the last assertion is the elementary criterion for infinite products.

(iii) On \(I_e\) the halves of \(C_e\) are \(\gamma\) and \(\gamma'\). By the claim, \(\gamma\) visits vertices of \(T_n\) only while it runs along its west strand of \(T_n\), since afterwards it traverses \(T_{n+1},T_{n+2},\dots\) in order; the same holds for \(\gamma'\) and the other west strand. So a vertex of \(T_n\) is visited by both halves if and only if it lies in \(S_n\cap S_n'\), and Lemma~\ref{lem:z11} gives the formula for \(\Pi_e\). Each \(T_n\) is finite, and the events depend on disjoint sets of vertices.

(iv) As in the proof of \cite[Proposition~14]{zerner}, apply the Borel--Cantelli lemmas under \(\PP\) to the independent events of (iii). If \(\sum m_n=\infty\), infinitely many of them occur almost surely, so \(\PP[|\Pi_e|=\infty\mid I_e]=1\) whenever \(\PP[I_e]>0\). If \(\sum m_n<\infty\), almost surely only finitely many occur, so \(\PP[|\Pi_e|=\infty\mid I_e]=0\) whenever \(\PP[I_e]>0\). Together with (ii) and the criteria (F1)--(F3) of Section~\ref{sec:tangles}, this proves (iv).
\end{proof}

The multiplicities are tuned as in \cite[Example~6, p.~5]{zerner}.

\begin{lemma}[Tuning]\label{lem:tuning}
Let \(b\in(0,1)\) and \(\ell_n=\lceil\log_{1/b}(n\log^2n)\rceil\) for \(n\ge3\). For \(\beta\in(0,1)\),
\[
\sum_{n\ge3}\beta^{\ell_n}<\infty\iff\beta\le b,\qquad \sum_{n\ge3}\ell_n\beta^{\ell_n}=\infty\iff\beta\ge b.
\]
\end{lemma}

\begin{proof}
Let \(y_n=n\log^2n\) and \(\lambda_n=\log_{1/b}y_n\), so that \(\lambda_n\le\ell_n<\lambda_n+1\) and \(\beta^{\lambda_n}=y_n^{-\gamma}\) with \(\gamma=\log(1/\beta)/\log(1/b)\). Hence \(\beta y_n^{-\gamma}<\beta^{\ell_n}\le y_n^{-\gamma}\), and \(\ell_n\) lies between two positive multiples of \(\log n\). So \(\sum\beta^{\ell_n}<\infty\) if and only if \(\sum n^{-\gamma}(\log n)^{-2\gamma}<\infty\), that is \(\gamma\ge1\), and \(\sum\ell_n\beta^{\ell_n}=\infty\) if and only if \(\sum n^{-\gamma}(\log n)^{1-2\gamma}=\infty\), that is \(\gamma\le1\).
\end{proof}

\section{Proofs of the theorems on chains}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:interval}]
\(M\) is the chain of Lemma~\ref{lem:chain} with \(T_n\) relabelled from \(n=3\), so part (i) of that lemma gives the properties of the graph. Let \(p\in(0,\frac12]\), \(r=p\), and \(h_n=f^n(p)\). By Corollary~\ref{cor:gadgets}, \(G_n\) has \((h,v,x)=(h_n,h_n,1-2h_n)\), and \(\mu^{\mH}_{G_n}\ge\psi(h_{n-1})\) for \(n\ge1\). By Lemma~\ref{lem:stack}(c), since \(|v-x|=|3h_n-1|\le1-h_n\) for \(h_n\in[0,\frac12]\),
\begin{equation}\label{eq:wheelstack}
v_{T_n}=\frac{(1-h_n)^{k_n}+(3h_n-1)^{k_n}}2\le(1-h_n)^{k_n},\qquad m_{T_n}\ge k_n\,\psi(h_{n-1})(1-h_n)^{k_n}.
\end{equation}

Let \(p\in(0,\frac12)\). By Lemma~\ref{lem:dyn}(c), \(h_n\in(0,\frac12)\), so \(v_{T_n}<1\) for all \(n\). Fix \(\lambda\in(f'(\hs),1)\). By Lemma~\ref{lem:dyn}(d), \(\varepsilon_n:=(\hs-h_n)/b\) satisfies \(|\varepsilon_n|\le C\lambda^n/b\), and \(1-h_n=b(1+\varepsilon_n)\). Since \(k_n\) is at most a constant multiple of \(\log n\), we get \(k_n|\varepsilon_n|\to0\). For \(|\varepsilon|\le\frac12\) we have \(e^{-2|\varepsilon|}\le1+\varepsilon\le e^{|\varepsilon|}\). So there is \(n_1\) such that for \(n\ge n_1\),
\[
\tfrac12\,b^{k_n}\le(1-h_n)^{k_n}\le2\,b^{k_n}\qquad\text{and}\qquad\psi(h_{n-1})\ge\tfrac12\psi(\hs)>0,
\]
where the second bound holds because \(h_{n-1}\to\hs\in(0,\frac12)\). By \eqref{eq:wheelstack} and Lemma~\ref{lem:tuning} with \(\beta=b\),
\[
\sum_{n\ge n_1}v_{T_n}\le2\sum_nb^{k_n}<\infty,\qquad\sum_{n\ge n_1}m_{T_n}\ge\tfrac14\psi(\hs)\sum_{n\ge n_1}k_nb^{k_n}=\infty .
\]
By Lemma~\ref{lem:chain}(iv), \(M\) is \(p\)-fragile for mirrors.

Let \(p=\frac12\). Then \(h_n=\frac12\) for all \(n\), since \(f(\frac12)=\frac12\). So \(x_{G_n}=0\), \(v_{T_n}=2^{-k_n}<1\) and \(x_{T_n}=0\), and \(\mu^{\mH}_{G_n}\le h_n=\frac12\) gives \(m_{T_n}\le k_n2^{-k_n}\) by \eqref{eq:stackmeet}. Since \(\frac12<b\) (as \(4\sqrt{11}>9\)), Lemma~\ref{lem:tuning} with \(\beta=\frac12\) gives \(\sum2^{-k_n}<\infty\) and \(\sum k_n2^{-k_n}<\infty\). By Lemma~\ref{lem:chain}(ii), \(\PP[I_e]>0\), so by Proposition~\ref{prop:z12} there is almost surely an infinite trajectory. By Lemma~\ref{lem:chain}(iii) and the Borel--Cantelli lemma, \(|\Pi_e|<\infty\) almost surely on \(I_e\), and \(M\) is not \(\frac12\)-fragile for mirrors by Lemma~\ref{lem:chain}(iv).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\(M\) is the chain of Lemma~\ref{lem:chain} with \(T_n=B_{k_{n+3}}\), so part (i) of that lemma gives the properties of the graph. Let \(p\in(0,\frac12]\), \(r=p\), and \(a=1-h_U(p)\in(0,\frac45]\). By Lemma~\ref{lem:stack}(c) with \(T=U\) and Lemma~\ref{lem:gadget}, equality holds in \eqref{eq:stackmeet}, and
\begin{equation}\label{eq:ladder}
v_{B_k}=\frac{a^k+(3p^2)^k}{2},\qquad m_{B_k}=k(1-a)a^{k-1}+\frac{a^k-(3p^2)^k}{2}.
\end{equation}
Since \(0\le3p^2\le a<1\), we get \(\frac12a^k\le v_{B_k}\le a^k<1\) and \(\frac{1-a}{a}\,ka^k\le m_{B_k}\le\frac1a\,ka^k\). By Lemma~\ref{lem:chain}(iv), \(M\) is \(p\)-fragile for mirrors if and only if \(\sum_na^{k_n}<\infty\) and \(\sum_nk_na^{k_n}=\infty\). By Lemma~\ref{lem:tuning} with \(b=\frac34\), this holds if and only if \(a=\frac34\), that is \(h_U(p)=\frac14\), that is \(p\in\{\frac3{10},\frac12\}\) by Lemma~\ref{lem:gadget}.

Explicitly, at \(a=\frac34\), with \(T_n=B_{k_{n+3}}\) relabelled by \(n\ge3\),
\[
v_{B_{k_n}}\le\Big(\frac34\Big)^{k_n}\le\frac1{n\log^2n},\qquad m_{B_{k_n}}\ge\frac{k_n}3\Big(\frac34\Big)^{k_n}>\frac{k_n}{4n\log^2n}\ge\frac{1}{4\log(4/3)\,n\log n}.
\]

If \(p\in(\frac3{10},\frac12)\), then \(a>\frac34\), so \(\sum v_n=\infty\) and \(\PP[I_e]=0\); by Proposition~\ref{prop:z12}, \(\PP[I_f]=0\) for every edge \(f\), and as there are countably many edges, all trajectories are almost surely finite. If \(p\in(0,\frac3{10})\), then \(a<\frac34\), so \(\PP[I_e]>0\) and \(\sum m_n<\infty\); by Proposition~\ref{prop:z12} there is almost surely an infinite trajectory, and by Lemma~\ref{lem:chain}(iii) \(|\Pi_e|<\infty\) almost surely on \(I_e\).
\end{proof}

Along the diagonal \(r=p\), the chain of ladders thus has infinite trajectories with finitely many pivots for \(p<\frac3{10}\), is fragile at \(p=\frac3{10}\), has only finite trajectories for \(\frac3{10}<p<\frac12\), and is fragile again at \(p=\frac12\).

We now make Theorem~\ref{thm:pair} precise. For even \(m\ge2\) we use the following facts about \(h_S=h_{S_m}\) at \(r=p\), see \eqref{eq:hS}.
\begin{enumerate}
\item[(H1)] Since \((3p-1)^m\ge0\) and \(|3p-1|\le1-p\) on \((0,\frac12]\), we have \(\frac12(1-p)^m\le h_S(p)\le(1-p)^m\), so \(0<h_S<1\), and \(h_S(\frac12)=2^{-m}\).
\item[(H2)] \(h_S'(p)=\frac m2\,[3(3p-1)^{m-1}-(1-p)^{m-1}]\) with \(m-1\) odd. This is negative for \(p\le\frac13\). On \((\frac13,\frac12]\) it is positive if and only if \(g(p)=\frac{3p-1}{1-p}>3^{-1/(m-1)}\), and \(g\) increases strictly from \(0\) to \(1\). So there is a unique \(p^*_m\in(\frac13,\frac12)\) such that \(h_S\) is strictly decreasing on \((0,p_m^*]\) and strictly increasing on \([p_m^*,\frac12]\); moreover \(p^*_m\to\frac12\) as \(m\to\infty\), and \(p^*_2=\frac25\).
\end{enumerate}
By (H1), \(h_S(p_1)/h_S(p_2)\ge\frac12\big(\frac{1-p_1}{1-p_2}\big)^m>1\) for every even \(m>\log2/\log\frac{1-p_1}{1-p_2}\).

\begin{theorem}\label{thm:pair-precise}
Let \(0<p_1<p_2\le\frac12\), let \(m\ge2\) be even with \(h_S(p_1)>h_S(p_2)\), and put \(c=h_S(p_2)\). For \(n\ge3\) let \(k_n'=\lceil\log_{1/(1-p_1)}(n\log^2n)\rceil\) and \(k_n=\lceil\log_{1/(1-c)}(n\log^2n)\rceil\), and let \(M\) be the chain \(\Br_{k'_3},S_m^{\parallel k_3},\Br_{k'_4},S_m^{\parallel k_4},\dots\) as in Lemma~\ref{lem:chain}. Then for \(p\in(0,\frac12]\), \(M\) is \(p\)-fragile for mirrors if and only if
\[
p\in F:=\{p_1\}\cup\{p\in(p_1,\tfrac12]:h_S(p)=c\}.
\]
The set \(F\) contains \(p_1\) and \(p_2\) and has at most three elements. If \(p_2<\frac12\) and \(m\) is so large that moreover \(p^*_m>p_2\) and \((2(1-p_2))^m>2\), then \(F=\{p_1,p_2\}\). If \(p_2=\frac12\), then \(F=\{p_1,p_3,\frac12\}\) for a unique \(p_3\in(p_1,\frac12)\).
\end{theorem}

\begin{proof}
Fix \(p\in(0,\frac12]\) and \(r=p\). For the braids, \eqref{eq:braid} with \(r=p\) and Zerner's bounds \cite[(10), p.~9]{zerner} give \(\min\{\frac p{1-p},\frac12\}(1-p)^k\le v_{\Br_k}\le(1-p)^k<1\) and \(kp(1-p)^{k-1}\le m_{\Br_k}\le kp(1-p)^{k-1}+(1-p)^k\). For the stacks, let \(\beta=1-h_S(p)\in(0,1)\). Lemma~\ref{lem:stack}(c) with \(T=S_m\) and Lemma~\ref{lem:series} give equality in \eqref{eq:stackmeet}, so \(kh_S\beta^{k-1}\le m_{S_m^{\parallel k}}\le kh_S\beta^{k-1}+\beta^k\), and \(v_{S_m^{\parallel k}}=\frac12[\beta^k+(v_S-x_S)^k]\le\beta^k\). For a lower bound note that \(v_S=1-(1-p)^m>0\). If \(v_S\ge x_S\), then \(v_{S_m^{\parallel k}}\ge\frac12\beta^k\). Otherwise \(\rho=(x_S-v_S)/(x_S+v_S)<1\) and \(v_{S_m^{\parallel k}}\ge\frac12\beta^k(1-\rho^k)\ge\frac12(1-\rho)\beta^k\). Thus, up to factors depending only on \(p\) and \(m\), the turn-back probabilities are \((1-p)^{k'}\) and \(\beta^k\), and the meeting probabilities are \(k'(1-p)^{k'}\) and \(k\beta^k\). By Lemma~\ref{lem:chain}(iv), \(M\) is \(p\)-fragile for mirrors if and only if
\[
\sum_n(1-p)^{k_n'}+\sum_n\beta^{k_n}<\infty\quad\text{and}\quad\sum_nk'_n(1-p)^{k'_n}+\sum_nk_n\beta^{k_n}=\infty .
\]
By Lemma~\ref{lem:tuning}, applied with \(b=1-p_1\) and with \(b=1-c\), the first condition says that \(p\ge p_1\) and \(h_S(p)\ge c\), and the second that \(p\le p_1\) or \(h_S(p)\le c\). Since \(h_S(p_1)>c\), the two conditions together hold exactly on \(F\).

By (H2), \(h_S\) takes each value at most twice, so \(|F|\le3\). If \(p_2<\frac12\), \(p^*_m>p_2\) and \((2(1-p_2))^m>2\), then \(h_S\) is strictly decreasing on \((p_1,p^*_m]\), so it equals \(c\) there only at \(p_2\), and on \((p^*_m,\frac12]\) it is at most \(h_S(\frac12)=2^{-m}<\frac12(1-p_2)^m\le c\) by (H1); hence \(F=\{p_1,p_2\}\). Such \(m\) exist because \(p_m^*\to\frac12\). If \(p_2=\frac12\), then \(c=2^{-m}\) and \(h_S<c\) on \([p^*_m,\frac12)\). As \(h_S(p_1)>c\), we get \(p_1<p^*_m\), and on \((p_1,p^*_m)\) the function \(h_S\) decreases strictly from a value above \(c\) to a value below \(c\), so it takes the value \(c\) exactly once.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Apply Theorem~\ref{thm:pair-precise}; Lemma~\ref{lem:chain}(i) gives the properties of the graph.
\end{proof}

A chain of stacks \(S_m^{\parallel k_n}\) alone, tuned to the level \(h_S=2^{-m}\) with \(m\) even, is fragile exactly at \(\frac12\) and at the solution \(p_3(m)\in(0,p_m^*)\) of \(h_S(p)=2^{-m}\); Theorem~\ref{thm:main} is the case \(m=2\), with \(p_3(2)=\frac3{10}\). We do not know whether every pair \(\{p_1,\frac12\}\) is the exact fragility set of some graph.

\section{Trees of tangles and a stationary graph}\label{sec:trees}

\paragraph{Trees.} Let \(T\) be a one-ended subtree of \(\Z^2\): a tree whose vertices are points of \(\Z^2\) and whose edges are edges of the lattice, any two of whose rays share a tail. As in \cite[Section~3]{zerner}, the ancestor \(A(x)\) of a vertex \(x\) is its neighbour on the ray from \(x\) to infinity, the tree of descendants of \(x\) (the vertices \(y\) with \(A^n(y)=x\) for some \(n\ge0\)) is finite, and \(H(x)\) is its height. In particular \(T\) has leaves, and \(H(A(x))>H(x)\).

\paragraph{Trees of tangles.} Let \(\Gamma=(\Gamma_x)_{x\in V(T)}\) be tangles, and let \(B_y\) be the closed disc of radius \(\frac14\) about a point \(y\in\Z^2\). Draw each \(\Gamma_x\) in a thin neighbourhood of the segment from \(x\) to \(A(x)\), by an orientation-preserving homeomorphism from its disc, such that its west exits end on \(\partial B_x\), its east exits end on \(\partial B_{A(x)}\), and the exits \(\mathrm{NW},\mathrm{NE}\) lie to the left of the segment directed from \(x\) to \(A(x)\). The neighbourhoods are pairwise disjoint and disjoint from the interiors of the discs \(B_y\). On the circle \(\partial B_y\) about a vertex \(y\) of \(T\), the endpoints of exits come in adjacent pairs, one pair for each edge of \(T\) at \(y\). If \(y\) has degree at least two in \(T\), join each endpoint by an arc inside \(B_y\) to the adjacent endpoint of the neighbouring pair; if \(y\) is a leaf, join its two endpoints. These \emph{corner arcs} can be drawn disjointly, close to \(\partial B_y\). Let \(M(T,\Gamma)\) be the resulting plane graph. If every \(\Gamma_x\) is a braid \(\Br_{K_x}\), then \(M(T,\Gamma)\) is Zerner's medial graph \(M(T_K)\) \cite[Sections~3 and~4]{zerner}: the arcs inside the braids join medial vertices through the inner corners at the ends of a bundle, and the corner arcs are the medial edges through the corners between consecutive edges of \(T\).

\begin{lemma}[Trees of tangles]\label{lem:tree}
Let \(T\) be a one-ended subtree of \(\Z^2\) and \(M=M(T,\Gamma)\) as above. Then \(M\) is a connected \(4\)-regular multigraph embedded in \(\R^2\) such that every compact set meets only finitely many edges. Let \(x_0\) be a leaf of \(T\), \(y_n=A^n(x_0)\), and let \(e\) be the corner arc at \(x_0\). Let \(p\in(0,\frac12]\), \(r=p\), and let \(v_n\) and \(m_n\) be the quantities \(v\) and \(m\) of \(\Gamma_{y_n}\). Then \(M\) is \(p\)-fragile for mirrors if and only if \(v_n<1\) for all \(n\), \(\sum_nv_n<\infty\) and \(\sum_nm_n=\infty\). If \(v_n<1\) for all \(n\), \(\sum_nv_n<\infty\) and \(\sum_nm_n<\infty\), then there is almost surely an infinite trajectory, and \(|\Pi_e|<\infty\) almost surely on \(I_e\).
\end{lemma}

\begin{proof}
We follow the proof of \cite[Proposition~15]{zerner}, with Lemma~\ref{lem:chain} in place of \cite[Propositions~14 and~7]{zerner}. The graph properties hold because every compact set meets only finitely many lattice edges and discs \(B_y\), every \(\Gamma_x\) is finite and connected, the corner arcs connect the tangles at every vertex of the connected tree \(T\), and every half-edge is used exactly once.

For a vertex \(x\) not on the ray \((y_n)\) with \(A(x)=y_{n}\) for some \(n\ge1\), let \(P_x\) consist of the tangles \(\Gamma_w\) and the corner arcs in the discs \(B_w\), for all descendants \(w\) of \(x\), including \(x\). These pieces are finite and pairwise disjoint, and together with the tangles \(\Gamma_{y_n}\) and the corner arcs in the discs \(B_{y_n}\) they make up \(M\). A piece \(P_x\) is joined to the rest of \(M\) only at the two east exits of \(\Gamma_x\), whose endpoints lie on \(\partial B_{y_n}\). Fix states at all vertices. In the half-edge graph of \(P_x\), every node has degree two except these two exits, so it consists of cycles and one path joining the two exits, the \emph{through-trail} of \(P_x\). Replace in the half-edge graph of \(M\) every through-trail by a single link and delete the cycles of the pieces.

On \(\partial B_{y_{n+1}}\), \(n\ge0\), the endpoints to the left of the ray lie between the exit \(\mathrm{NE}\) of \(\Gamma_{y_n}\) and the exit \(\mathrm{NW}\) of \(\Gamma_{y_{n+1}}\), both of which lie to the left of the ray by the choice of labels. They come in pairs, each pair being the two exits of a piece, and consecutive endpoints are joined by corner arcs. After the replacement, \(\mathrm{NE}\) of \(\Gamma_{y_n}\) is therefore joined to \(\mathrm{NW}\) of \(\Gamma_{y_{n+1}}\) by a single path; likewise \(\mathrm{SE}\) of \(\Gamma_{y_n}\) is joined to \(\mathrm{SW}\) of \(\Gamma_{y_{n+1}}\) on the right, and \(e\) joins the two west exits of \(\Gamma_{y_0}\). So we obtain the half-edge graph of the chain \(M'\) of Lemma~\ref{lem:chain} with \(T_n=\Gamma_{y_n}\) and the edge \(e\), in the states of the vertices of the \(\Gamma_{y_n}\). Each contracted path is finite. Hence the trajectory of \(e\) is infinite in \(M\) if and only if it is infinite in \(M'\), and then its halves in \(M\) arise from its halves in \(M'\) by inserting finite segments. A through-trail replaces a single link, which lies on one half only, so no vertex of a piece is visited by both halves. By Lemma~\ref{lem:z11}, applied in \(M\) and in \(M'\), on \(I_e\) the sets \(\Pi_e\) in \(M\) and in \(M'\) coincide.

Under \(\PP_{p,p}\) the states of the vertices of the \(\Gamma_{y_n}\) have the same law in \(M\) and in \(M'\). So \(\PP[I_e]\) and \(\PP[|\Pi_e|=\infty\mid I_e]\) are the same for \(M\) and \(M'\). By the criteria (F1)--(F3), applied to \(M\) and to \(M'\), \(M\) is \(p\)-fragile for mirrors if and only if \(M'\) is, and Lemma~\ref{lem:chain}(iv) gives the criterion. In the last case, \(\PP[I_e]>0\) by Lemma~\ref{lem:chain}(ii), so Proposition~\ref{prop:z12} applied to \(M\) gives an infinite trajectory almost surely, and Lemma~\ref{lem:chain}(iii) with the Borel--Cantelli lemma gives \(|\Pi_e|<\infty\) almost surely on \(I_e\).
\end{proof}

The labels in Lemma~\ref{lem:tree} are fixed by the drawing. Exchanging \(\mathrm{NW}\leftrightarrow\mathrm{SW}\) and \(\mathrm{NE}\leftrightarrow\mathrm{SE}\) changes neither \(v_T\) nor \(m_T\).

\begin{lemma}[Symmetric drawings]\label{lem:symm}
Every \(G_n\), and every stack \(G_n^{\parallel k}\), has a drawing in a disc centred at the origin that is invariant under the reflection \(\varrho(x,y)=(x,-y)\), with \(\varrho\) mapping the exits \(\mathrm{NW},\mathrm{NE}\) to \(\mathrm{SW},\mathrm{SE}\).
\end{lemma}

\begin{proof}
For \(G_n\) we use induction, with the exits ending at the four diagonal points of the unit circle. A single vertex at the origin with four straight half-edges is symmetric. Draw \(W\) in the unit disc as in Figure~\ref{fig:wheel}(a), scaled down; this drawing is \(\varrho\)-invariant, with \(\varrho(a)=d\), \(\varrho(b)=c\) and \(\varrho(z)=z\). Choose small discs \(D_u\) with \(D_d=\varrho(D_a)\), \(D_c=\varrho(D_b)\) and \(D_z\) centred at the origin. Choose orientation-preserving homeomorphisms \(\phi_a,\phi_b\) onto \(D_a,D_b\) as in the definition of substitution, and put \(\phi_d=\varrho\circ\phi_a\circ\varrho\), \(\phi_c=\varrho\circ\phi_b\circ\varrho\), and \(\phi_z=\) the similarity onto \(D_z\). These are orientation-preserving, and they map the exits of \(G_n\) to the correct half-edges. For instance, \(\phi_d\) maps the exit \(\mathrm{NW}\) of \(G_n\) to \(\varrho\) of the point on \(\mathrm{SW}_a\), the edge from \(a\) to \(d\), and that point lies on \(\mathrm{NW}_d\), the edge from \(d\) to \(a\). If \(G_n\) is drawn \(\varrho\)-invariantly, then \(\varrho\) maps the copy at \(a\) onto the copy at \(d\), the copy at \(b\) onto the copy at \(c\), and the copy at \(z\) onto itself, so the drawing of \(G_{n+1}=W[G_n]\) is \(\varrho\)-invariant. For the stack, place \(\varrho\)-invariant copies, scaled to radius \(\frac12\), with centres at \((0,y_j)\), \(y_j=k+1-2j\), and draw the joining arcs so that \(\varrho\) maps the arcs between copies \(j\) and \(j+1\) to those between copies \(k-j\) and \(k+1-j\).
\end{proof}

\paragraph{The construction.} Let \(k_i'\), \(L(i)\) and \(T_i'=G_{L(i)}^{\parallel k_i'}\) be as in Theorem~\ref{thm:stationary}. Fix, for each \(i\), a \(\varrho\)-invariant drawing of \(T'_i\) in a thin neighbourhood of the segment from \((0,0)\) to \((1,0)\), with its west exits ending on \(\partial B_{(0,0)}\), its east exits on \(\partial B_{(1,0)}\), and \(\mathrm{NW},\mathrm{NE}\) above the segment; it exists by Lemma~\ref{lem:symm}, after a homeomorphism that commutes with \(\varrho\). Let \(\bT\) be a random one-ended subtree of \(\Z^2\), \(\rho\) its first vertex in a fixed enumeration of \(\Z^2\), and \(X_n=H(A^n(\rho))\). Then \((X_n)\) is strictly increasing and \(X_n\ge n\). Following \cite[proof of Theorem~9]{zerner}, choose integers \(0=t_0<t_1<\cdots\) recursively such that
\begin{equation}\label{eq:ti}
\PP[X_{t_{i-1}+1}>t_i]\le2^{-i}\qquad(i\ge1).
\end{equation}
These depend only on the law of \(\bT\). Let \(\iota(a,a')\) be the smallest \(i\ge0\) with \(a\le t_i<a'\), and \(\iota(a,a')=a\) if there is no such \(i\). For every vertex \(x\) of \(\bT\) let \(\Gamma_x=T'_{\iota(H(x),H(A(x)))}\), drawn as the image of the fixed drawing under the orientation-preserving isometry \(\tau_x\) of \(\R^2\) that maps \((0,0)\) to \(x\) and \((1,0)\) to \(A(x)\). Draw the corner arcs in every disc \(B_y\) by the same rule, along a circle about \(y\). Let \(M=M(\bT,\Gamma)\).

\begin{lemma}[Depth schedule]\label{lem:schedule}
For \(p\in(0,\frac12)\) and \(r=p\), \(v_{T_i'}<1\) for all \(i\), \(\sum_iv_{T'_i}<\infty\) and \(\sum_im_{T_i'}=\infty\). For \(p=\frac12\), \(v_{T_i'}=2^{-k'_i}<1\), \(\sum_iv_{T'_i}<\infty\) and \(\sum_im_{T'_i}<\infty\). Moreover \(T'_i\) has \(k_i'5^{L(i)}\le C(\log(i+2))^5\) vertices, for a constant \(C\).
\end{lemma}

\begin{proof}
Let \(p\in(0,\frac12)\) and \(h_L=f^L(p)\). Set \(\lambda=e^{-1/2}\). Since \(e<\frac{25}9\), we have \(\lambda>\frac35>f'(\hs)\) by Lemma~\ref{lem:dyn}(d), which gives \(C_1=C_1(p)\) with \(|h_L-\hs|\le C_1\lambda^L\) for all \(L\). As \(L(i)\ge2\log\log(i+16)\), we get \(\lambda^{L(i)}\le1/\log(i+16)\). Since \((\log y)^2\le y\) for \(y\ge1\), we have \((i+3)\log^2(i+3)\le(i+16)^2\), and so \(k'_i\le1+2\log(i+16)/\log(1/b)\le C_2\log(i+16)\). Hence \(\varepsilon_i:=(\hs-h_{L(i)})/b\) satisfies \(k'_i|\varepsilon_i|\le C_3:=C_1C_2/b\) for all \(i\). This is where the depth enters. Because \(L(i)\to\infty\), there is \(i_1\) with \(|\varepsilon_i|\le\frac12\) for \(i\ge i_1\), and then
\[
e^{-2C_3}\,b^{k'_i}\le(1-h_{L(i)})^{k'_i}=b^{k'_i}(1+\varepsilon_i)^{k'_i}\le e^{C_3}\,b^{k'_i}.
\]
As in \eqref{eq:wheelstack}, by Corollary~\ref{cor:gadgets} and Lemma~\ref{lem:stack}(c), \(v_{T'_i}\le(1-h_{L(i)})^{k_i'}<1\) and \(m_{T'_i}\ge k'_i\,\psi(h_{L(i)-1})(1-h_{L(i)})^{k'_i}\), where \(L(i)\ge1\) and \(\psi(h_{L(i)-1})\to\psi(\hs)>0\). Since \(k'_i=\ell_{i+3}\) in the notation of Lemma~\ref{lem:tuning}, that lemma with \(\beta=b\) gives \(\sum_iv_{T_i'}<\infty\) and \(\sum_im_{T'_i}=\infty\). For \(p=\frac12\), as in the proof of Theorem~\ref{thm:interval}, \(v_{T'_i}=2^{-k'_i}\) and \(m_{T'_i}\le k'_i2^{-k'_i}\), and Lemma~\ref{lem:tuning} with \(\beta=\frac12<b\) shows that both series converge. Finally \(5^{L(i)}\le5\cdot5^{2\log\log(i+16)}=5(\log(i+16))^{2\log5}\), so \(k'_i5^{L(i)}\le5C_2(\log(i+16))^{1+2\log5}\le5C_2(\log(i+16))^5\), and \(\log(i+16)\le\log8+\log(i+2)\le4\log(i+2)\).
\end{proof}

The factor \(2\) in \(L(i)\) can be replaced by any \(c>1/\log(1/f'(\hs))\approx1.684\): choose \(\lambda\in(f'(\hs),1)\) with \(c\log(1/\lambda)\ge1\). We do not know whether smaller depths work; the proof needs \(k'_i\,|f^{L(i)}(p)-\hs|\) to stay bounded.

\begin{proof}[Proof of Theorem~\ref{thm:stationary}]
\emph{Factor and graph.} The maps \(A\) and \(H\) commute with all symmetries of \(\Z^2\), and \(\iota\) is deterministic. Let \(\sigma\) be a symmetry of \(\Z^2\). If \(\sigma\) preserves orientation, then \(\sigma\circ\tau_x=\tau_{\sigma x}\), where \(\tau_{\sigma x}\) is formed in \(\sigma\bT\). Otherwise \(\sigma\circ\tau_x=\tau_{\sigma x}\circ\varrho\), and the fixed drawings are \(\varrho\)-invariant. The corner arcs are drawn by a rule that commutes with \(\sigma\). Hence \(M\) is a factor of \(\bT\), as in \cite[Corollary~10 and proof of Theorem~1]{zerner}. Lemma~\ref{lem:tree} gives the graph properties.

\emph{Indices along a ray.} Let \(i_n=\iota(X_n,X_{n+1})\), so that \(\Gamma_{A^n(\rho)}=T'_{i_n}\). The following facts are from the proof of \cite[Theorem~9]{zerner}. Since the intervals \([X_n,X_{n+1})\) are disjoint and the \(X_n\) are distinct, every integer occurs at most twice among the \(i_n\). By \eqref{eq:ti} and the Borel--Cantelli lemma, the event \(\Omega_0\) that \(X_{t_{i-1}+1}\le t_i\) for all large \(i\) has probability one. On \(\Omega_0\), for each large \(i\) let \(N_i\) be the largest \(n\) with \(X_n\le t_i\). Then \(N_i>t_{i-1}\) and \(X_{N_i}\le t_i<X_{N_i+1}\). For \(j<i\) we have \(t_j\le t_{i-1}<N_i\le X_{N_i}\), so \(i_{N_i}=i\). Thus on \(\Omega_0\) every large integer occurs among the \(i_n\). Finally, if \(\iota(a,a')=i\ge1\) with \(a\le t_i<a'\), then \(t_{i-1}<a\) by minimality, so \(i-1\le t_{i-1}<a\); hence \(\iota(a,a')\le a\).

\emph{Fragility.} Fix a realization in \(\Omega_0\) on which \(\bT\) is one-ended, and let \(p\in(0,\frac12]\). By Lemma~\ref{lem:schedule}, \(\sum_nv_{T'_{i_n}}\le2\sum_iv_{T'_i}<\infty\), and every \(v_{T'_{i_n}}\) is less than \(1\). If \(p<\frac12\), then \(\sum_nm_{T'_{i_n}}\ge\sum_{i\ge i_0}m_{T'_i}=\infty\) for some \(i_0\), and if \(p=\frac12\), then \(\sum_nm_{T'_{i_n}}\le2\sum_im_{T'_i}<\infty\). Let \(x_0\) be a leaf of \(\bT\). Since \(\bT\) is one-ended, the ray from \(x_0\) and the ray from \(\rho\) share a tail, so the sequence \((\Gamma_{A^n(x_0)})_n\) agrees with \((\Gamma_{A^n(\rho)})_n\) after shifts of the index. So the same convergence and divergence holds along the ray from \(x_0\), and every \(v\) there is less than \(1\). By Lemma~\ref{lem:tree}, \(M\) is \(p\)-fragile for mirrors for every \(p\in(0,\frac12)\). For \(p=\frac12\), Lemma~\ref{lem:tree} shows that \(M\) is not \(\frac12\)-fragile for mirrors, that infinite trajectories exist almost surely, and that \(|\Pi_e|<\infty\) almost surely on \(I_e\) for the corner arc \(e\) at \(x_0\). The event \(\Omega_0\) does not depend on \(p\).

\emph{Intensity.} By Lemma~\ref{lem:schedule} and \(\iota(a,a')\le a\), \(\Gamma_x\) has at most \(C(\log(H(x)+2))^5\) vertices, all within distance \(1\) of \(x\). A unit square contains vertices of \(\Gamma_x\) only for at most \(16\) lattice points \(x\). If \(\bT\) is stationary, then \(\E[|\Gamma_x|;x\in V(\bT)]=\E[|\Gamma_0|;0\in V(\bT)]\) for every \(x\), so the expected number of vertices of \(M\) in a unit square is at most \(16\,C\,\E[(\log(H(0)+2))^5;0\in V(\bT)]<\infty\).
\end{proof}

The same reduction applies to every family of tangles along the tree. With ladders it gives a stationary version of Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:ladder-tree}
Let \(\bT\), \(\iota\) and the drawing rules be as above, but with \(\Gamma_x=B_{\kappa(\iota(H(x),H(A(x))))}\), where \(\kappa(i)=\lceil\log_{4/3}((i+3)\log^2(i+3))\rceil\) and \(B_k\) is the ladder of Theorem~\ref{thm:main}, drawn \(\varrho\)-invariantly. Then the resulting graph is a factor of \(\bT\), and almost surely, for \(p\in(0,\frac12]\), it is \(p\)-fragile for mirrors if and only if \(p\in\{\frac3{10},\frac12\}\). If \(\bT\) is stationary and \(\E[\log(H(0)+2);0\in V(\bT)]<\infty\), then the expected number of vertices in a unit square is finite.
\end{corollary}

\begin{proof}
A ladder \(B_k\) has a \(\varrho\)-invariant drawing, the stack of \(k\) copies of \(U\) as in Figure~\ref{fig:gadget}(b). The proof of Theorem~\ref{thm:main} shows \(v_{B_k}\) and \(m_{B_k}/k\) between positive multiples of \(a^k\), with \(a=1-h_U(p)\). By Lemma~\ref{lem:tuning} with \(b=\frac34\), \(\sum_iv_{B_{\kappa(i)}}<\infty\) if and only if \(a\le\frac34\), and \(\sum_im_{B_{\kappa(i)}}=\infty\) if and only if \(a\ge\frac34\). On \(\Omega_0\), every integer occurs at most twice along the ray and every large integer occurs. So \(\sum_nv_n\) and \(\sum_i v_{B_{\kappa(i)}}\) converge or diverge together, and likewise for \(m\). Lemma~\ref{lem:tree} and Lemma~\ref{lem:gadget} give fragility exactly when \(a=\frac34\), that is \(p\in\{\frac3{10},\frac12\}\). The ladder at \(x\) has \(2\kappa(\iota(H(x),H(A(x))))\le C\log(H(x)+2)\) vertices, and the intensity bound follows as in the proof of Theorem~\ref{thm:stationary}.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[General \(r\)]\label{rem:r}
All vertices of the chain \(M\) of Theorem~\ref{thm:main} are in braid orientation, with Zerner's colouring convention (black faces contain the vertices of the underlying graph; with the colours swapped the curve below becomes \(r^2+(1-p-r)^2=\frac14\)), so by Lemma~\ref{lem:series}, under \(\PP_{p,r}\) the gadget has \((h_U,v_U,x_U)=(p^2+s^2,\,2r-r^2,\,2ps)\) with \(s=1-p-r\). Since \(v_U>0\), the argument of the proof of Theorem~\ref{thm:pair-precise} gives \(v_{B_k}\) and \(m_{B_k}/k\) between positive multiples of \((1-h_U)^k\), and Lemmas~\ref{lem:chain} and~\ref{lem:tuning} show that \(M\) is \((p,r)\)-fragile for mirrors if and only if
\[
p^2+(1-p-r)^2=\tfrac14 .
\]
In the coordinates \((p,s)\) this is the quarter circle \(p^2+s^2=\frac14\), \(p>0\), \(s\ge0\). It meets the diagonal \(r=p\), that is \(s=1-2p\), at \((p,s)=(\frac3{10},\frac25)\) and \((\frac12,0)\), and it meets the line \(r=1-p\) of bond percolation, \(s=0\), only at \(p=\frac12\), in accordance with \cite[Proposition~3]{zerner}. For every \(r\in(1-\frac{\sqrt2}2,\frac12)\) it contains two values of \(p\). For chains and trees of braids, in contrast, fragility does not depend on \(r\) \cite[remark after the proof of Theorem~1, p.~10]{zerner}. For the graphs of Theorems~\ref{thm:interval} and~\ref{thm:stationary} we have no information off the diagonal: for \(r\ne p\) the gadgets \(G_n\) are not symmetric under exchanging \(\mH\) and \(\mV\), and Corollary~\ref{cor:law} does not apply.
\end{remark}

\begin{remark}[Finitely many gadget types]\label{rem:finite}
Let every tangle of a chain be a stack \((T^j)^{\parallel k}\) of copies of one of finitely many tangles \(T^1,\dots,T^J\), with any multiplicities. Let \(N_j(k)\) be the number of tangles in the chain equal to \((T^j)^{\parallel k}\), and \(R_j\) the radius of convergence of \(\sum_kN_j(k)z^k\). Fix \(p\) with \(v_{T^j}(p)>0\) for all \(j\) (this always holds when \(p,r>0\), since putting every vertex in one mirror state turns light back along the west outer face), and let \(a_j=1-h_{T^j}(p)\). As in the proof of Theorem~\ref{thm:pair-precise}, \(v_{(T^j)^{\parallel k}}\) is at least a positive multiple of \(a_j^k\), and \(m_{(T^j)^{\parallel k}}\) is at most a multiple of \(ka_j^k\). If the chain is \(p\)-fragile for mirrors, then all \(N_j(k)\) are finite, \(\sum_j\sum_kN_j(k)a_j^k<\infty\) and \(\sum_j\sum_kkN_j(k)a_j^k=\infty\). So for some \(j\) the power series \(\sum_kN_j(k)z^k\) converges at \(z=a_j\) while its derivative diverges there, and since both have radius of convergence \(R_j\), this forces \(a_j=R_j\). Hence the fragility set lies in \(\bigcup_j\{p:h_{T^j}(p)=1-R_j\}\). It is finite if no \(h_{T^j}\) is constant, as for single vertices and for the tangles \(S_m\). Theorem~\ref{thm:interval} escapes this restriction because its tangles are stacks of infinitely many different gadgets \(G_n\), whose functions \(h_{G_n}=f^n\) converge to the constant \(\hs\) on \((0,\frac12)\).
\end{remark}

\begin{proposition}\label{prop:borel}
Let \(M\) be a chain of tangles as in Lemma~\ref{lem:chain}, and let \(F\) be the set of \(p\in(0,\frac12]\) such that \(M\) is \(p\)-fragile for mirrors. Then \(F\) is the intersection of an \(F_\sigma\) subset and a \(G_\delta\) subset of \((0,\frac12]\).
\end{proposition}

\begin{proof}
At \(r=p\), each \(v_n\) and \(m_n\) is a polynomial in \(p\), a finite sum over the states of \(T_n\), and hence continuous. By Lemma~\ref{lem:chain}(iv), \(F=A_1\cap A_2\cap A_3\), where \(A_1=\bigcap_n\{v_n<1\}\) is a countable intersection of relatively open sets, \(A_2=\{\sum_nv_n<\infty\}=\bigcup_{K\in\N}\bigcap_{N\in\N}\{\sum_{n\le N}v_n\le K\}\) is a countable union of relatively closed sets, and \(A_3=\{\sum_nm_n=\infty\}=\bigcap_{K\in\N}\bigcup_{N\in\N}\{\sum_{n\le N}m_n>K\}\) is a countable intersection of relatively open sets. So \(A_2\) is \(F_\sigma\) and \(A_1\cap A_3\) is \(G_\delta\).
\end{proof}

By Lemma~\ref{lem:tree}, the same holds for a tree of tangles \(M(T,\Gamma)\) with a fixed tree \(T\).

\begin{remark}[Other fragility sets; not proved here]\label{rem:sets}
Theorems~\ref{thm:interval}, \ref{thm:main} and~\ref{thm:pair} realize the fragility sets \((0,\frac12)\), \(\{\frac3{10},\frac12\}\) and sets \(\{p_1,p_2\}\). We expect, but do not prove here, that every \(A\subseteq(0,\frac12]\) such that \(A\cap(0,\frac12)\) is relatively closed in \((0,\frac12)\) is the fragility set of a chain of tangles. A possible route adds to the chain of Theorem~\ref{thm:interval} further families of stacks of composite gadgets, such as a single vertex in parallel or in series with \(G_n\), whose pass probabilities converge to non-constant functions of \(p\). Each family would be tuned so that its turn-back probabilities are summable exactly outside a prescribed interval. We have not written out a complete proof. Proposition~\ref{prop:borel} does not exclude sets such as \((0,\frac12)\cap\mathbb Q\).
\end{remark}

\begin{remark}[Open questions]\label{rem:open}
Which subsets of \((0,\frac12]\) are fragility sets of plane graphs, or of chains (Remark~\ref{rem:sets})? Is the graph of Theorem~\ref{thm:interval} \((p,r)\)-fragile for mirrors for some \(r\ne p\)? Is every pair \(\{p_1,\frac12\}\) the exact fragility set of some graph? By Quas' theorem, the conjecture that all trajectories on \(\Z^2\) are finite for \(p\in(0,\frac12)\) is equivalent to \(\Z^2\) not being \(p\)-fragile for mirrors for any such \(p\) \cite[Section~1]{zerner}. Theorems~\ref{thm:interval} and~\ref{thm:stationary} show that plane graphs, and stationary ones (of finite intensity, granted the tail bound discussed after Theorem~\ref{thm:stationary}), can be \(p\)-fragile for mirrors on the whole range \((0,\frac12)\) of Quas' theorem.
\end{remark}

\begin{remark}[Exact check]\label{rem:script}
The ancillary script, distributed with this paper as
\begin{center}\texttt{pei-2026-mirror-fragility-check.py}\end{center}
(Python standard library, exact rational arithmetic), builds tangles by the compositions and substitutions of Section~\ref{sec:tangles}, enumerates all \(3^n\) state assignments of their \(n\) vertices, follows the strands, and compares exact polynomials with the closed forms above. As in the first version, it confirms \eqref{eq:braid}, that is Zerner's formula (9) together with the meeting law, for braids with \(1\) to \(8\) vertices at general \((p,r)\); Lemma~\ref{lem:series} for \(S_m\), \(1\le m\le8\); the stack formulas \eqref{eq:stacklaw} and \eqref{eq:stackmeet}, with equality, for the ladders \(B_1,\dots,B_4\) and for \(S_3^{\parallel k}\) and \(S_4^{\parallel k}\) with \(k=1,2\); and Lemma~\ref{lem:gadget}. For the wheel it confirms Lemma~\ref{lem:wheel}, the decomposition and the case table of Section~\ref{sec:wheelcomp}, the event used for \(\psi\), and \(\varphi_W=14\psi\). It checks Lemma~\ref{lem:subst} configuration by configuration on all \(3^{10}\) states of \(W[U]\), and the law of \(W[U]\) at general \((p,r)\). It verifies Lemma~\ref{lem:dyn}: the factorization, the absence of zeros of \(f'\) in \([0,\frac12]\) by Sturm's theorem, the Taylor form of \(f'\), and \(\hs\), \(f(\hs)=\hs\) and \(0<f'(\hs)<\frac35\) in exact arithmetic in \(\mathbb Q(\sqrt{11})\). It also checks Euler's formula for the drawings of \(W\), \(W[U]\) and \(W[W]\). It runs in a few seconds and reports that all checks pass.
\end{remark}

\section{Computation of the wheel polynomial}\label{sec:wheelcomp}

We prove Lemma~\ref{lem:wheel}. Fix \(q\in[0,\frac12]\) and write \(s=1-2q\). For an outer vertex \(w\in\{a,b,c,d\}\) let \(w^+\) and \(w^-\) be the next and the previous outer vertex in the clockwise order \(a,b,c,d\). The half-edges at \(w\) are, in clockwise order, its exit, the side to \(w^+\), the spoke \(wz\) and the side to \(w^-\). Its two corner states are \(\alpha_w\), which pairs the exit with the side to \(w^+\) and the spoke with the side to \(w^-\), and \(\beta_w\), which pairs the exit with the side to \(w^-\) and the side to \(w^+\) with the spoke. Its crossing state \(\chi_w\) pairs the exit with the spoke. Under \(\PP_q\) these have probabilities \(q,q,s\). A strand arriving at \(w\) leaves it as follows:
\begin{center}
\begin{tabular}{lccc}
\toprule
arriving along & \(\alpha_w\) & \(\beta_w\) & \(\chi_w\)\\
\midrule
the exit & side to \(w^+\) & side to \(w^-\) & spoke\\
the side from \(w^-\) & spoke & exit & side to \(w^+\)\\
the side from \(w^+\) & exit & spoke & side to \(w^-\)\\
the spoke & side to \(w^-\) & side to \(w^+\) & exit\\
\bottomrule
\end{tabular}
\end{center}
The centre \(z\) pairs its spokes as \(\{za,zb\mid zc,zd\}\), as \(\{za,zd\mid zb,zc\}\), or, in its crossing state, as \(\{za,zc\mid zb,zd\}\). The rotation of the plane by \(90^\circ\) about \(z\) maps \(a\to b\to c\to d\to a\), \(\alpha_w\to\alpha_{w'}\) and \(\beta_w\to\beta_{w'}\) for the image \(w'\) of \(w\), \(\{za,zb\mid zc,zd\}\) to \(\{za,zd\mid zb,zc\}\), and the crossing state of \(z\) to itself; it exchanges the patterns \(\mH\) and \(\mV\).

\emph{Case \(\{za,zb\mid zc,zd\}\).} Replace \(z\) by two arcs that join \(za\) to \(zb\) and \(zc\) to \(zd\). This does not change the strands, except that they no longer visit \(z\). In the resulting tangle, \(a\) and \(b\) are joined by two edges, the side \(ab\) and the arc \(a\)--\(z\)--\(b\), and so are \(d\) and \(c\), while the sides \(ad\) and \(bc\) remain. This is the ladder \(B_2=U\perp U\) of Section~\ref{sec:stacks}: the upper copy of \(U\) has the west vertex \(a\) and the east vertex \(b\), with the exits \(\mathrm{NW},\mathrm{NE}\) and with the sides \(ad,bc\) as its exits \(\mathrm{SW},\mathrm{SE}\), and the lower copy has the vertices \(d\) and \(c\). By Lemmas~\ref{lem:stack}(c) and~\ref{lem:gadget}, with \(a(q)=1-h_U(q)=4q-5q^2\),
\[
\PP_q[\pat=\mH\mid z=\{za,zb\mid zc,zd\}]=h_{B_2}(q),\qquad \PP_q[\pat=\mV\mid z=\{za,zb\mid zc,zd\}]=v_{B_2}(q),
\]
and \(x_{B_2}(q)=\frac12(a(q)^2-9q^4)=8q^2-20q^3+8q^4\).

\emph{Case \(\{za,zd\mid zb,zc\}\).} By the rotation, \(\PP_q[\pat=\mH,\ z=\{za,zd\mid zb,zc\}]=\PP_q[\pat=\mV,\ z=\{za,zb\mid zc,zd\}]=q\,v_{B_2}(q)\).

\emph{Case \(z\) crossing.} A strand arriving at \(z\) along a spoke leaves along the opposite spoke. Table~\ref{tab:tree} follows the strand from \(\mathrm{NW}\), that is from the exit of \(a\). In each line, the states of \(a\) and of the outer vertices in the order in which the strand first meets them determine its whole course and its end. The lines in each column cover all states of these vertices, so the lines of the table partition the event that \(z\) is crossing into cylinder events. For instance, in the fifth line of the first column the strand runs from \(a\) (in \(\alpha_a\)) to \(b\), arriving along the side from \(b^-=a\). In \(\alpha_b\) it leaves along the spoke, crosses \(z\) to \(d\), and leaves \(d\) (in \(\alpha_d\)) along the side to \(d^-=c\). In \(\chi_c\) it continues to \(c^-=b\), and arriving along the side from \(b^+=c\) it leaves through the exit of \(b\), which is \(\mathrm{NE}\). The pattern is \(\mH\).

\begin{table}[t]
\centering
\small
\begin{tabular}{rll@{\qquad}rll@{\qquad}rll}
\toprule
\multicolumn{3}{c}{\(a\) in \(\alpha_a\)} & \multicolumn{3}{c}{\(a\) in \(\beta_a\)} & \multicolumn{3}{c}{\(a\) in \(\chi_a\)}\\
\midrule
1 & \(\beta_b\) & \(\mH\) & 1 & \(\alpha_d\) & \(\mV\) & 1 & \(\alpha_c\,\alpha_b\) & \(\mH\)\\
2 & \(\alpha_b\,\chi_d\) & \(\mV\) & 2 & \(\beta_d\,\alpha_b\,\alpha_c\) & \(\mH\) & 2 & \(\alpha_c\,\beta_b\,\alpha_d\) & \(\mX\)\\
3 & \(\alpha_b\,\alpha_d\,\alpha_c\) & \(\mX\) & 3 & \(\beta_d\,\alpha_b\,\beta_c\) & \(\mV\) & 3 & \(\alpha_c\,\beta_b\,\beta_d\) & \(\mH\)\\
4 & \(\alpha_b\,\alpha_d\,\beta_c\) & \(\mV\) & 4 & \(\beta_d\,\alpha_b\,\chi_c\) & \(\mX\) & 4 & \(\alpha_c\,\beta_b\,\chi_d\) & \(\mV\)\\
5 & \(\alpha_b\,\alpha_d\,\chi_c\) & \(\mH\) & 5 & \(\beta_d\,\beta_b\,\alpha_c\) & \(\mH\) & 5 & \(\alpha_c\,\chi_b\,\alpha_d\) & \(\mV\)\\
6 & \(\alpha_b\,\beta_d\,\alpha_c\) & \(\mH\) & 6 & \(\beta_d\,\beta_b\,\beta_c\) & \(\mX\) & 6 & \(\alpha_c\,\chi_b\,\beta_d\) & \(\mH\)\\
7 & \(\alpha_b\,\beta_d\,\beta_c\) & \(\mV\) & 7 & \(\beta_d\,\beta_b\,\chi_c\) & \(\mV\) & 7 & \(\alpha_c\,\chi_b\,\chi_d\) & \(\mX\)\\
8 & \(\alpha_b\,\beta_d\,\chi_c\) & \(\mX\) & 8 & \(\beta_d\,\chi_b\) & \(\mH\) & 8 & \(\beta_c\,\alpha_d\,\alpha_b\) & \(\mV\)\\
9 & \(\chi_b\,\beta_c\) & \(\mX\) & 9 & \(\chi_d\,\alpha_c\) & \(\mX\) & 9 & \(\beta_c\,\alpha_d\,\beta_b\) & \(\mX\)\\
10 & \(\chi_b\,\alpha_c\,\alpha_d\) & \(\mV\) & 10 & \(\chi_d\,\beta_c\,\alpha_b\) & \(\mV\) & 10 & \(\beta_c\,\alpha_d\,\chi_b\) & \(\mH\)\\
11 & \(\chi_b\,\alpha_c\,\beta_d\) & \(\mH\) & 11 & \(\chi_d\,\beta_c\,\beta_b\) & \(\mH\) & 11 & \(\beta_c\,\beta_d\) & \(\mV\)\\
12 & \(\chi_b\,\alpha_c\,\chi_d\) & \(\mX\) & 12 & \(\chi_d\,\beta_c\,\chi_b\) & \(\mX\) & 12 & \(\beta_c\,\chi_d\,\alpha_b\) & \(\mV\)\\
13 & \(\chi_b\,\chi_c\,\alpha_d\) & \(\mH\) & 13 & \(\chi_d\,\chi_c\,\alpha_b\) & \(\mH\) & 13 & \(\beta_c\,\chi_d\,\beta_b\) & \(\mH\)\\
14 & \(\chi_b\,\chi_c\,\beta_d\) & \(\mV\) & 14 & \(\chi_d\,\chi_c\,\beta_b\) & \(\mV\) & 14 & \(\beta_c\,\chi_d\,\chi_b\) & \(\mX\)\\
15 & \(\chi_b\,\chi_c\,\chi_d\) & \(\mX\) & 15 & \(\chi_d\,\chi_c\,\chi_b\) & \(\mX\) & 15 & \(\chi_c\) & \(\mX\)\\
\bottomrule
\end{tabular}
\caption{The strand from \(\mathrm{NW}\) when \(z\) is crossing: the states of the outer vertices in the order in which the strand first meets them after \(a\), and the resulting pattern. Vertices not listed are not met.}
\label{tab:tree}
\end{table}

Summing the probabilities of the lines with pattern \(\mH\), with \(q\) for each \(\alpha\) or \(\beta\) and \(s\) for each \(\chi\), gives
\[
g(q):=\PP_q[\pat=\mH\mid z\text{ crossing}]=q(q+2q^2s+q^3+qs^2)+q(qs+2q^3+q^2s+qs^2)+s(q^2+q^3+3q^2s),
\]
which simplifies to \(g=q^2+2q^2s+5q^2s^2+4q^3s+3q^4=8q^2-20q^3+15q^4\). Adding the three cases,
\[
h_W(q)=q\,h_{B_2}(q)+q\,v_{B_2}(q)+s\,g(q)=q\,(1-x_{B_2}(q))+(1-2q)\,g(q)=f(q).
\]
With \(h_W=v_W\) this proves the first part of Lemma~\ref{lem:wheel}.

\emph{The meeting event.} Let \(z\) be crossing, \(a\) in \(\chi_a\), \(b\) in \(\alpha_b\), \(c\) in \(\alpha_c\), and \(d\) in \(\alpha_d\) or \(\chi_d\). This has probability \(s\cdot s\cdot q\cdot q\cdot(1-q)=\psi(q)\). By line~1 of the third column, the pattern is \(\mH\), and the strand from \(\mathrm{NW}\) runs \(a\to z\to c\to b\to\mathrm{NE}\), so it visits \(z\). The strand from \(\mathrm{SW}\) starts at the exit of \(d\). In \(\chi_d\) it goes directly along the spoke \(dz\) to \(z\). In \(\alpha_d\) it goes along the side to \(d^+=a\), passes \(a\) (in \(\chi_a\)) along the side to \(b\), and leaves \(b\) (in \(\alpha_b\), arriving from \(b^-=a\)) along the spoke to \(z\). In both cases it visits \(z\), which is in state \(\mX\). This proves the second part of Lemma~\ref{lem:wheel}.

\end{document}